\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,decorations.pathreplacing,positioning}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\MA}{\operatorname{MA}}
\newcommand{\dir}{\operatorname{dir}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ddc}{\dd\dd^c}
\newcommand{\one}{\mathbf{1}}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\definecolor{figNavy}{RGB}{28,53,87}
\definecolor{figBlue}{RGB}{65,118,158}
\definecolor{figSky}{RGB}{230,240,248}
\definecolor{figWarm}{RGB}{192,76,52}
\definecolor{figBlush}{RGB}{251,232,226}
\definecolor{figGray}{RGB}{108,117,125}
\definecolor{figTeal}{RGB}{42,126,118}

\title[Joints problem via projections of Monge--Amp\`ere measures]{Joints problem via projections\\ of Monge--Amp\`ere measures}

\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}

\date{December 30, 2026}

\begin{document}

\begin{abstract}
We introduce a projection method for joints based on the complex Monge--Amp\`ere measure. In characteristic zero it gives a proof of the sharp finite bound of Chao and Yu and its equality case without polynomial interpolation. If $L$ lines in dimension $d$ form $J = \binom{x}{d}$ joints with $x \ge d$, then $L \ge \binom{x}{d-1}$. The polynomial is replaced by a plurisubharmonic envelope of logarithmic growth lying below a quadratic obstacle at each joint, written in coordinates along the lines through that joint. Its complex Monge--Amp\`ere measure has mass one, and at each joint it projects to a measure of density at most $d!$ in squared-radius coordinates, whatever the angles between the lines. A harmonic comparison along each line limits how much of this mass a joint can carry. The same argument gives the sharp degree bound for complex algebraic curves. The contact measure also remembers the arguments of the coordinates, and keeping them yields a quantitative loss of volume when the transverse directions change along a line. As a consequence, if $d, k \ge 3$, each joint selects $d$ independent lines, each line is selected at $k$ joints, and there are $\binom{k+d-1}{d} + s$ joints, then $k + d - 1$ hyperplanes account for all but $O_d(ks/h)$ joints and $O_d(s/h)$ lines, where $h$ is the minimum, over all lines, of the multiplicity of the most frequent transverse basis on that line.
\end{abstract}

\maketitle

% ============================================================================
\section{Introduction}
% ============================================================================

Take $m$ hyperplanes in general position in $\F^d$, where $m \ge d \ge 2$. Intersecting them $d - 1$ at a time produces $\binom{m}{d-1}$ lines. At each of the $\binom{m}{d}$ intersections of $d$ hyperplanes, $d$ of these lines meet with linearly independent directions. Can one obtain as many such points with fewer lines?

Let $\cL$ be a finite set of affine lines in $\F^d$. A \emph{joint} of $\cL$ is a point incident to $d$ lines of $\cL$ with linearly independent directions. Write $\cJ$ for any nonempty subset of the joints of $\cL$, and set $J = \abs{\cJ}$ and $L = \abs{\cL}$. For real $x \ge j - 1$ we put
\[
\binom{x}{j} = \frac{x(x-1)\cdots(x-j+1)}{j!},
\]
with the convention $\binom{n}{j} = 0$ for integers $0 \le n < j$.

The joints problem goes back to Chazelle, Edelsbrunner, Guibas, Pollack, Seidel, Sharir, and Snoeyink~\cite{CEG92} in connection with visibility and line arrangements in $\R^3$. Early combinatorial bounds in three dimensions gradually lowered the exponent, culminating in Feldman and Sharir's $O(L^{112/69}\log^{6/23} L)$ bound~\cite{FS05}. Following Dvir's use of the polynomial method over finite fields~\cite{Dvi09}, Guth and Katz~\cite{GK10} established the sharp exponent $J = O(L^{3/2})$ in $\R^3$ by interpolating a low-degree vanishing polynomial. The higher-dimensional bound $J = O_d(L^{d/(d-1)})$ followed in work of Kaplan, Sharir, and Shustin~\cite{KSS10} and Quilodr\'an~\cite{Qui10}; Carbery and Iliopoulou~\cite{CI14} treated arbitrary fields, and Zhang~\cite{Zha20} proved a multiplicity generalization. Answering Guth's question on the optimal constant in dimension three~\cite[Section~2.5]{G16}, Yu and Zhao~\cite{YZ23} found the sharp leading constant, which is $\sqrt{2}/3$ in $\R^3$. Chao and Yu~\cite{CY} then found smaller local regions that give the exact finite answer, determine the equality case, and give the sharp degree bound for algebraic curves.

All of these sharp bounds use an auxiliary polynomial. A polynomial of degree at most $D$ in $d$ variables has about $D^d/d!$ coefficients, but its restriction to a line has only $D + 1$, and this disparity can be used on every line at once, even when the directions at a joint are nearly dependent. Guth asked in his MIT lectures~\cite{G12} and his Namboodiri lectures~\cite{G15} whether the joints theorem can be proved without polynomials. The obvious alternatives fail for clear reasons. Counting projections as in the Loomis--Whitney inequality stops working once the lines are tilted away from the axes; the incidence axioms of a simple matroid do not by themselves give $O(L^{3/2})$~\cite{GS15}; and the multilinear estimates for tubes~\cite{BCT06,G10} need the directions to be quantitatively transverse.

In this paper we give such a proof in characteristic zero. It is built from a projection, a local capacity at each joint, and the complex Monge--Amp\`ere equation. It recovers the exact finite bound, the equality case, and the curve bound of Chao and Yu. It also keeps track of angular information that is lost in the polynomial version of the argument (Remark~\ref{rem:poly-dict}), and this gives a quantitative stability theorem for regular configurations.

\medskip
\noindent\textbf{Main results.}
Our first theorem recovers the sharp finite bound and equality characterization of Chao and Yu in characteristic zero.

\begin{theorem}[Chao--Yu~\cite{CY}, Theorems~1.2 and~1.3, characteristic zero]\label{thm:finite}
Let $\cL$ be a finite set of affine lines in $\F^d$, $d \ge 2$, over a field $\F$ of characteristic zero, and let $\cJ$ be a nonempty subset of the joints of $\cL$. If $J = \binom{x}{d}$ with $x \ge d$, then
\[
L \ge \binom{x}{d-1}.
\]
In case of equality, $x$ is an integer and there exist $x$ affine hyperplanes in $\F^d$ in general position whose $d$-fold intersections are precisely $\cJ$ and whose $(d-1)$-fold intersections are precisely $\cL$.
\end{theorem}

Here \emph{general position} means that every $d$ hyperplanes meet in a single point and distinct $d$-tuples give distinct points. Chao and Yu proved Theorem~\ref{thm:finite} over every field by a refinement of the polynomial method. Our proof is analytic and works over $\C$. This is enough in characteristic zero: the coordinates of a finite configuration generate a finitely generated extension of $\Q$, which embeds in $\C$, and the embedding preserves ranks, incidences, and equalities of subspaces. The hyperplanes in the equality case and in the stability theorem below are produced in Section~\ref{sec:recovery} by an argument that takes place over $\F$ itself.

To formulate our stability results, select at each $p \in \cJ$ a set of $d$ witnessing lines $\ell_{p,1},\dots,\ell_{p,d} \in \cL$ with linearly independent directions. Write $p \sim \ell$ (or $\ell \sim p$) when $p$ selects $\ell$, and discard lines with no selected incidence. The configuration is called \emph{$k$-regular} if every line is selected at exactly $k$ points; then $dJ = kL$, so Theorem~\ref{thm:finite} gives
\[
\frac{d}{k} = \frac{L}{J} \ge \frac{\binom{x}{d-1}}{\binom{x}{d}} = \frac{d}{x - d + 1},
\]
that is, $x \ge k + d - 1$ and $J \ge \binom{k+d-1}{d}$. We write $s = J - \binom{k+d-1}{d} \ge 0$ for the excess over the hyperplane arrangement.

For a selected incidence $p \sim \ell$, project the other $d - 1$ selected directions at $p$ to the quotient $\F^d/\dir(\ell)$, where $\dir(\ell)$ is the one-dimensional direction space of $\ell$. Write $\cD_{p,\ell}$ for the unordered set of the resulting $d - 1$ one-dimensional subspaces; picking a nonzero representative of each yields a basis of $\F^d/\dir(\ell)$. In dimension three, $\cD_{p,\ell}$ records the two planes spanned by $\ell$ and the other two selected lines at $p$, and the question is whether this pair of planes stays the same as $p$ moves along $\ell$. For a one-dimensional subspace $D \subset \F^d/\dir(\ell)$, define
\[
n_\ell(D) = \#\{q \sim \ell : D \in \cD_{q,\ell}\}, \qquad
m_p = \max_{\ell \sim p} \max_{D \notin \cD_{p,\ell}} n_\ell(D),
\]
with an empty maximum equal to $0$. Thus $m_p$ is the largest number of joints on a line selected at $p$ that share a transverse direction absent at $p$; in particular, $m_p = 0$ if and only if $\cD_{q,\ell}$ is constant along every line selected at $p$. To record repetitions of an entire transverse basis, set
\[
h = \min_{\ell \in \cL} \max_{\cB} \#\{p \sim \ell : \cD_{p,\ell} = \cB\},
\]
where $\cB$ ranges over the transverse bases occurring on $\ell$, so that $1 \le h \le k$.

\begin{theorem}\label{thm:loss}
Let $d, k \ge 3$ and let $(\cJ,\cL)$ be a $k$-regular joints configuration over a field of characteristic zero. Put $M = k + d - 1$ and $s = J - \binom{M}{d}$. Then
\begin{equation}\label{eq:loss}
s \ge \frac{c_d}{k} \sum_{p \in \cJ} m_p, \qquad
c_d = \frac{1}{200\,000\,(100 d)^{d-3}}.
\end{equation}
\end{theorem}

If $s = 0$, then~\eqref{eq:loss} forces the transverse basis $\cD_{p,\ell}$ to be constant along every line. In general, choose on each line a basis that occurs at least $h$ times. A joint that disagrees with the chosen basis on one of its lines misses one of its directions, so $m_p \ge h$, and by~\eqref{eq:loss} there are $O_d(ks/h)$ such joints. Applying the numerical bound in dimension $d - 1$ inside the hyperplanes spanned by the chosen bases, we show that one family of $M$ hyperplanes accounts for the remaining joints, up to a further loss of the same order.

\begin{theorem}\label{thm:stability}
Under the hypotheses of Theorem~\ref{thm:loss}, there exist $M$ distinct affine hyperplanes in $\F^d$ and a subset $\cJ_0 \subset \cJ$ such that
\[
\abs{\cJ \setminus \cJ_0} \ll_d \frac{ks}{h}
\qquad\text{and}\qquad
\#\{\ell \in \cL : \text{no point of } \cJ_0 \text{ selects } \ell\} \ll_d \frac{s}{h}.
\]
Each $p \in \cJ_0$ is the transverse intersection of $d$ of these hyperplanes, its selected lines are their $(d-1)$-fold intersections, and the set $\cD_{p,\ell}$ is constant over the retained selected incidences of each line.
\end{theorem}

For fixed $d$ and $k \to \infty$, the omitted points and lines make up a proportion $o(1)$ of the configuration whenever $s = o(k^{d-1})$; if $h \ge ck$ for a fixed $c > 0$, then $s = o(k^d)$ suffices. The hyperplanes may have further intersections outside $\cJ_0$. Theorem~\ref{thm:stability} is a partial result towards Chao and Yu's stability conjecture~\cite[Conjecture~4.8]{CY}, which allows the lines to carry different numbers of joints and asks for no rate. (In a companion manuscript~\cite{Hu} we use a separate polynomial argument to prove a direction estimate over arbitrary fields and to rule out positive excess below the scale $k^2$ in dimension three. The proofs in the present paper do not depend on~\cite{Hu}.)

The same method works for smooth complex algebraic curves in place of lines, and gives the complex case of Chao and Yu's degree bound.

\begin{theorem}[Chao--Yu~\cite{CY}, Theorem~1.4, complex case]\label{thm:curves}
Let $\cC$ be a finite collection of irreducible affine algebraic curves in $\C^d$, $d \ge 2$. At each of $J = \binom{x}{d}$ distinct points ($x \ge d$), select $d$ curves of $\cC$ that are smooth there and have linearly independent tangent directions. Writing $k_C$ for the number of selected points on $C$, we have
\[
\sum_{C \in \cC} \deg C \ge \sum_{C \in \cC} \min\{k_C, \deg C\} \ge \binom{x}{d-1}.
\]
\end{theorem}

Chao and Yu state the bound for $\sum_{C \in \cC} \deg C$. The truncated middle term follows from their statement by replacing each incidence on a curve with $k_C \le \deg C$ by its tangent line; in our proof it comes out of the harmonic comparison on the Riemann surface.

\medskip
\noindent\textbf{Where the idea comes from.}
The starting point is the definition of a joint: at a joint, $d$ lines with independent directions meet. When the lines are parallel to the coordinate axes, projecting a joint onto the coordinate hyperplanes identifies the lines through it, and the Loomis--Whitney inequality gives the right exponent. For tilted lines one wants a substitute for this projection. Concretely, give each line one unit of length and let it divide this unit among the joints on it, as numbers $b_{p,\ell} \ge 0$ with $\sum_{p \sim \ell} b_{p,\ell} = 1$. Each joint then receives $d$ lengths, hence a box $B_p = \prod_{\ell \sim p} [0, b_{p,\ell}]$, which we think of as the \emph{capacity} available at $p$. What one would like is a lower bound $\sum_p \vol_d(B_p) \ge 1/d!$ of isoperimetric type. If all the boxes have the same volume $W$, the arithmetic--geometric mean inequality gives $d J W^{1/d} \le L$, and the two inequalities together give the sharp constant of Yu and Zhao. The volume bound is the hard part, and it cannot hold for arbitrary allocations; the relevant ones are additive in a point potential and a line potential, as in~\cite[Lemma~2.3]{YZ23}.

The first thing one might try in real space is to take a convex $1$-Lipschitz function $u$ on $\R^d$ and attach to each joint $p$ its subdifferential $K_p^* = \partial u(p)$. The projection of $K_p^*$ to the direction $v$ of a line $\ell$ through $p$ lies in the subdifferential of $u|_\ell$. Along $\ell$ these intervals have disjoint interiors and lie in $[-1,1]$, so their lengths satisfy the line budget up to a factor of two. The trouble is the passage back to volume. If $v_1,\dots,v_d$ are the unit directions at $p$ and $b_i$ are the widths, the map $\xi \mapsto (\xi \cdot v_i)_i$ gives only
\[
\abs{\det(v_1,\dots,v_d)}\,\vol_d(K_p^*) \le \prod_{i=1}^d b_i,
\]
and the determinant can be arbitrarily small. Unlike the estimates of Bennett, Carbery and Tao~\cite[Theorem~7.1]{BCT06} and Guth~\cite[Theorem~2]{G10}, Theorem~\ref{thm:finite} makes no transversality assumption, so the bound has to be uniform over all nonzero determinants. One might hope to absorb the determinants by rescaling each line by a single factor $s_\ell > 0$. The next example shows that this fails already for an extremal arrangement.

\begin{example}[Obstruction to per-line rescaling]\label{ex:six-planes}
In $\R^3$, take six planes in general position with normal vectors
\[
n_1 = e_1,\quad n_2 = e_2,\quad n_3 = e_3,\quad
n_4 = (1,1,1),\quad n_5 = (1,2,3),\quad n_6 = (2,3,5).
\]
Every triple of normals is linearly independent, and generic offsets avoid fourfold intersections. Giving the line of planes $i, j$ the direction $u_{ij} = n_i \times n_j$, the absolute determinant at a triple is $D_{ijk} = \abs{\det(u_{ij}, u_{ik}, u_{jk})} = \abs{\det(n_i, n_j, n_k)}^2$. If positive per-line scales $s_{ij}$ satisfied $s_{ij} s_{ik} s_{jk} D_{ijk} = 1$ at every triple, then two products of triples covering the same multiset of pairs would agree. Direct calculation gives
\[
D_{136} D_{145} D_{235} D_{246} = 81 \neq 256 = D_{135} D_{146} D_{236} D_{245},
\]
so no such normalization exists. The frames at different joints therefore have to be chosen independently, and yet lengths along a common line still have to be compared.
\end{example}

This is where nonlinear elliptic equations come in. Envelopes are the standard way to impose a constraint at every point, here a capacity at every joint, and the Monge--Amp\`ere equation, which is closely tied to the isoperimetric inequality, is the natural tool for distributing a fixed amount of mass in this way. In the complex setting it has one more property that matters here: the Monge--Amp\`ere operator commutes with holomorphic changes of coordinates, $A^*(\ddc u)^d = (\ddc(u \circ A))^d$, so when the measure is read in the frame at a joint, no determinant appears. We now outline the proof.

\smallskip
\emph{1. The envelope and its projection.}
We fix the configuration and let a parameter $T$ tend to infinity. Changing the frame at a joint multiplies radii by bounded factors, possibly very large ones, and so changes logarithmic radii by $O(1)$. We compare values over logarithmic distances of order $T$ and divide by $T$ at the end, so these errors disappear in the limit. This requires functions of logarithmic growth. On $\R^d$ a convex function of logarithmic growth is constant, as one sees on any line, but on $\C^d$ there are many plurisubharmonic functions with growth $\log^+\norm{Z} + O(1)$.

In the $k$-regular case, put a quadratic obstacle of depth $T$ and scale $\delta = e^{-T}$ at each joint $p$, written in coordinates $z = (z_1,\dots,z_d)$ along the selected lines through $p$ via $A_p(z) = p + \delta F_p z$ (Figure~\ref{fig:overview}). Let $U$ be the largest plurisubharmonic function of logarithmic growth lying below all the obstacles. Its Monge--Amp\`ere measure has total mass $1$, lives on the contact sets $E_p$, and in the coordinates at $p$ it equals $(\ddc\norm{z}^2)^d$; the matrix $F_p$ does not appear. In polar coordinates $z_j = \rho_j e^{i\theta_j}$, the map
\begin{equation}\label{eq:intro-proj}
z \longmapsto x = \bigl(2\abs{z_1}^2, \dots, 2\abs{z_d}^2\bigr)
\end{equation}
sends $\frac{1}{d!}\MA(U)|_{E_p}$ to a measure on $\R_{\ge 0}^d$ whose density at $x$ is the proportion $\sigma\{\theta \in \T^d : (x,\theta) \in \cE_{p,T}\}$ of angles at which contact occurs. In particular the density is at most $1$, and summing over the joints gives
\begin{equation}\label{eq:intro-mass}
\sum_{p \in \cJ} \int_{\cE_{p,T}} \dd x\,\dd\sigma(\theta) = \frac{1}{d!}.
\end{equation}
The coordinates $x_j$ have a second meaning: they are slopes of the convex function $M_p(y) = \max_{\abs{z_j}\le e^{y_j}} (U(A_p(z)) + T)$ of the logarithmic radii $y_j$ (Lemma~\ref{lem:slopes}). So an upper bound for the growth of $U$ near $p$ excludes some slopes, and the volume that remains is what we call the capacity of $p$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, scale=0.86, every node/.style={font=\small}]
  % Panel 1: Global C^d with joints, tilted frames, and variable tube
  \begin{scope}[shift={(0,0)}]
    \node[font=\footnotesize\bfseries, figNavy] at (2.05, 3.35) {(a) Local frames \& tube};
    \draw[figGray, dashed, line width=0.6pt] (0.05, 1.50) -- (4.05, 1.50);
    \node[figGray, font=\scriptsize] at (3.95, 1.26) {$\ell$};
    \fill[figSky, opacity=0.75]
      (0.85, 1.72) .. controls (1.55, 2.22) and (2.45, 2.22) .. (3.15, 1.72)
      -- (3.15, 1.28) .. controls (2.45, 0.78) and (1.55, 0.78) .. (0.85, 1.28) -- cycle;
    \draw[figBlue, line width=0.8pt]
      (0.85, 1.72) .. controls (1.55, 2.22) and (2.45, 2.22) .. (3.15, 1.72);
    \draw[figBlue, line width=0.8pt]
      (0.85, 1.28) .. controls (1.55, 0.78) and (2.45, 0.78) .. (3.15, 1.28);
    \begin{scope}[shift={(0.85,1.50)}]
      \draw[figNavy, fill=figBlush, rotate=18, line width=0.8pt] (0,0) ellipse (0.42 and 0.19);
      \draw[figWarm, ->, line width=0.75pt] (0,0) -- (0.58, 0);
      \draw[figWarm, ->, line width=0.75pt] (0,0) -- (0.38, 0.44);
      \fill[figNavy] (0,0) circle (1.5pt);
      \node[below left, font=\scriptsize, figNavy] at (-0.08,-0.16) {$p$};
      \node[above, font=\scriptsize, figWarm] at (0.10,0.48) {$F_p$};
    \end{scope}
    \begin{scope}[shift={(3.15,1.50)}]
      \draw[figNavy, fill=figBlush, rotate=-26, line width=0.8pt] (0,0) ellipse (0.40 and 0.18);
      \draw[figWarm, ->, line width=0.75pt] (0,0) -- (-0.56, 0);
      \draw[figWarm, ->, line width=0.75pt] (0,0) -- (-0.28, 0.47);
      \fill[figNavy] (0,0) circle (1.5pt);
      \node[below right, font=\scriptsize, figNavy] at (0.08,-0.16) {$q$};
      \node[above, font=\scriptsize, figWarm] at (-0.10,0.50) {$F_q$};
    \end{scope}
    \draw[<->, figBlue, line width=0.65pt] (2.0, 1.50) -- (2.0, 2.08);
    \node[right, font=\scriptsize, figBlue] at (2.02, 1.79) {$e^{H(t)}$};
    \node[font=\scriptsize, figGray] at (2.05, 0.22) {scales $\delta_p = e^{-r_p T}$};
  \end{scope}

  \draw[->, figGray, line width=0.85pt] (4.35, 1.55) -- (4.95, 1.55);

  % Panel 2: Envelope U beneath quadratic obstacles Q_p
  \begin{scope}[shift={(5.30,0)}]
    \node[font=\footnotesize\bfseries, figNavy] at (2.05, 3.35) {(b) Envelope $U \le \min_p Q_p$};
    \draw[figGray!60, line width=0.5pt] (0.1, 0.56) -- (4.0, 0.56);
    \draw[figGray, dashed, line width=0.75pt, domain=0.45:1.95, samples=40]
      plot (\x, {1.02 + 2.5*(\x - 1.15)^2});
    \draw[figGray, dashed, line width=0.75pt, domain=2.15:3.65, samples=40]
      plot (\x, {1.16 + 2.5*(\x - 2.95)^2});
    \draw[figNavy, line width=1.2pt]
      (0.15, 2.58) .. controls (0.45, 2.08) and (0.72, 1.52) .. (0.90, 1.176)
      plot[domain=0.90:1.40, samples=25] (\x, {1.02 + 2.5*(\x - 1.15)^2})
      .. controls (1.68, 1.68) and (2.38, 1.77) .. (2.72, 1.292)
      plot[domain=2.72:3.18, samples=25] (\x, {1.16 + 2.5*(\x - 2.95)^2})
      .. controls (3.42, 1.70) and (3.68, 2.18) .. (3.95, 2.60);
    \draw[figWarm, line width=2.2pt, domain=0.90:1.40, samples=20]
      plot (\x, {1.02 + 2.5*(\x - 1.15)^2});
    \draw[figWarm, line width=2.2pt, domain=2.72:3.18, samples=20]
      plot (\x, {1.16 + 2.5*(\x - 2.95)^2});
    \node[below, font=\scriptsize, figWarm] at (1.15, 0.99) {$E_p$};
    \node[below, font=\scriptsize, figWarm] at (2.95, 1.13) {$E_q$};
    \node[above, font=\scriptsize, figGray] at (1.68, 2.42) {$Q_p$};
    \node[above, font=\scriptsize, figGray] at (3.42, 2.42) {$Q_q$};
    \node[above, font=\scriptsize, figNavy] at (2.05, 1.74) {$U$};
    \node[font=\scriptsize, figGray] at (2.05, 0.14) {$\int_{\bigcup_p E_p} \MA(U) = 1$};
  \end{scope}

  \draw[->, figGray, line width=0.85pt] (9.65, 1.55) -- (10.25, 1.55);

  % Panel 3: Pushforward to slope-phase space Delta_d x T^d
  \begin{scope}[shift={(10.65,0)}]
    \node[font=\footnotesize\bfseries, figNavy] at (2.20, 3.35) {(c) Projection to $\Delta_d \times \T^d$};
    \draw[->, figGray, line width=0.65pt] (0.20, 0.72) -- (2.15, 0.72) node[right, font=\scriptsize] {$x_1$};
    \draw[->, figGray, line width=0.65pt] (0.20, 0.72) -- (0.20, 2.74) node[left, font=\scriptsize] {$x_2$};
    \draw[figGray, dashed, line width=0.65pt] (1.98, 0.72) -- (0.20, 2.50);
    \fill[figSky] (0.20,0.72) -- (1.06,0.72) -- (0.86,1.38) -- (0.20,1.58) -- cycle;
    \draw[figNavy, line width=0.9pt] (0.20,0.72) -- (1.06,0.72) -- (0.86,1.38) -- (0.20,1.58) -- cycle;
    \node[figNavy, font=\scriptsize] at (0.58, 1.06) {$P_p$};
    \node[figGray, font=\scriptsize] at (1.40, 1.76) {$\Delta_d$};
    \draw[figTeal, line width=0.85pt] (3.48, 1.78) circle (0.56);
    \fill[figBlush] (3.48,1.78) -- ++(25:0.56) arc (25:75:0.56) -- cycle;
    \draw[figWarm, line width=1.15pt] (3.48,1.78) ++(25:0.56) arc (25:75:0.56);
    \node[font=\scriptsize, figTeal] at (3.48, 0.96) {$\theta \in \T^d$};
    \node[font=\scriptsize, figWarm] at (3.94, 2.46) {cut};
    \node[font=\scriptsize, figGray] at (2.20, 0.14) {$x_j = 2\abs{z_j}^2$, density $\le d!$};
  \end{scope}
\end{tikzpicture}
\caption{Overview of the method: (a) local affine charts $A_p(z) = p + \delta_p F_p z$ adapted to the witnessing lines at each joint and linked along a line $\ell$ by a variable-radius harmonic tube; (b) the plurisubharmonic envelope $U$ beneath the quadratic obstacles $Q_p$, concentrating its Monge--Amp\`ere mass $1$ on $\bigcup_p E_p$; (c) the determinant-free projection to slope--phase space $\Delta_d \times \T^d$, where harmonic cuts bound the local capacity $P_p$ and phase interference excludes an additional angular region.}
\label{fig:overview}
\end{figure}

\smallskip
\emph{2. Harmonic comparison along a line.}
This already explains the $d$ consecutive factors in $\binom{k+d-1}{d}$. Let $\ell$ be a line selected at $k$ joints with parameters $t_1,\dots,t_k$, and compare $U$ outside the discs $\abs{t - t_q} \le \delta$ with the harmonic function
\[
H(t) = -\frac{k-1}{k} T + \frac{1}{k} \sum_{q=1}^k \log\abs{t - t_q},
\]
which is $-T + O(1)$ on each circle and $\log\abs{t} + O_T(1)$ at infinity. If we enlarge the $i$-th logarithmic radius at $p$ by $u = T/2$ and keep the other radii fixed, the maximum principle bounds the growth of the envelope by $u/k + O(1)$, which gives $x_i \le 1/k + O(T^{-1})$. This produces boxes of volume $k^{-d}$ and only the bound $J \ge k^d/d!$.

The improvement comes from letting the transverse radius vary with $t$. We test $U$ on the tube of points within distance $e^{H(t)}$ of $L(t)$. On each boundary circle this radius is $O(\delta)$, so the tube stays where the obstacle controls $U$. Locally $e^H$ is the modulus of the holomorphic function $e^{H + i\widetilde{H}}$, and since a ball is invariant under rotations, the phase of this function does not matter; the maximum over the tube is again subharmonic in $t$. At $\abs{t - t_p} = \delta e^{T/2}$ the transverse radius has grown by the factor $e^{T/(2k)}$, while the bound on $U$ is the same as before. The slopes are therefore confined to the smaller polytope
\[
S_k = \biggl\{x \in \R_{\ge 0}^d : k x_i + \sum_{j \ne i} x_j \le 1 \ \ (1 \le i \le d)\biggr\}.
\]
Its volume is $V_k = 1/(k(k+1)\cdots(k+d-1))$ (Lemma~\ref{lem:symm}), so $J V_k \ge 1/d!$ is exactly $J \ge \binom{k+d-1}{d}$. For $d = 3$ and $k = 4$ the capacity falls from $1/64$ to $1/120$ and the bound rises from $64/6$ to $20$, which is attained by six planes in general position. When the lines carry different numbers of joints, we let the depths $a_p$ and radii $r_p$ vary from joint to joint (Theorem~\ref{thm:capacity}). With equal radii, balancing the boxes and applying Brunn--Minkowski gives the Yu--Zhao bound. With $a_p = r_p = 1/z_p$ the two harmonic functions coincide, the regions become the convex bodies of Chao and Yu, and the weights $z_p$ are found by minimizing a convex function (Section~\ref{sec:bounds}). The comparison uses only a local parameter at each joint and the order of the pole at infinity, so it also works on the normalization of an algebraic curve; this proves Theorem~\ref{thm:curves} (Section~\ref{sec:curves}).

\smallskip
\emph{3. Angles and stability.}
The projection~\eqref{eq:intro-proj} forgets the arguments $\theta_j$ of the coordinates, but the contact measure~\eqref{eq:intro-mass} does not. For a $k$-regular configuration the available volume exceeds the mass by exactly $J V_k - 1/d! = s V_k$, so every further piece of volume we can exclude bounds $s$ from below. Suppose a line $\ell$ through $p$ carries $m = m_p > 0$ other joints that share a transverse direction $D \notin \cD_{p,\ell}$. At those joints we can widen the tube inside the plane $\Pi$ spanned by $\ell$ and $D$. Reading the result in a unitary frame at $p$ adapted to $D$ (the obstacle $\norm{z}^2$ is unitarily invariant) gives a new inequality involving $x_v = \abs{\sum_{j=2}^d \overline{\nu_j}\sqrt{x_j}\, e^{i\theta_j}}^2$, a quantity that depends on the relative phases of the coordinates. If one averages over $\theta$ first, the new inequality follows from the old ones and gives nothing. If one keeps $\theta$, then near $\theta_2 = \theta_3$ the two coordinates add up, the inequality fails, and a set of measure $\gg_d (m_p/k) V_k$ in $S_k \times \T^d$ is excluded (Section~\ref{sec:loss}). Summing over the joints gives Theorem~\ref{thm:loss}. Counting inside the hyperplanes then gives Theorem~\ref{thm:stability} and the equality case of Theorem~\ref{thm:finite} (Section~\ref{sec:recovery}).

\medskip
\noindent\textbf{Limitations.}
The method has three limitations. First, it uses complex analysis and so works only in characteristic zero; we do not know a non-polynomial capacity argument in positive characteristic. Second, the angular estimate behind Theorem~\ref{thm:stability} needs transverse directions to repeat along a line. If the $k$ transverse bases on a line are all different and their directions are spread out ($h = 1$ and $m_p = O(1)$), each joint contributes only $O_d(1/k)$, which gives stability for $s = o(k^{d-1})$ but not in the full range $s = o(k^d)$. The argument also assumes $k$-regularity, whereas~\cite[Conjecture~4.8]{CY} allows lines with different numbers of joints (Section~\ref{sec:open}). Third, the complex envelope proves the inequality $\sum_p \vol_d(B_p) > 1/d!$ for real boxes, but it does not give maps of the boxes in real space. Appendix~\ref{app:real-boxes} constructs such maps in dimension three from the strict inequality, and Appendix~\ref{app:dissection} gives an explicit dissection of the simplex for a complete hyperplane arrangement.

\smallskip
{\centering\small\color[RGB]{117,49,172}\bfseries A Lean 4 formalization is in progress.\par}
\medskip
\noindent\textbf{Organization of the paper.}
Section~\ref{sec:envelope} constructs the envelope, computes its Monge--Amp\`ere measure on the contact sets, and proves the slope lemma. Section~\ref{sec:capacity} carries out the harmonic comparison along a line and proves the capacity theorem. Section~\ref{sec:bounds} deduces the homogeneous bound and the numerical part of Theorem~\ref{thm:finite}. Section~\ref{sec:loss} proves Theorem~\ref{thm:loss}, and Section~\ref{sec:recovery} proves Theorem~\ref{thm:stability} and the equality case of Theorem~\ref{thm:finite}. Section~\ref{sec:curves} treats algebraic curves, and Section~\ref{sec:open} poses a question about stability. The appendices give real maps for boxes and a dissection for the extremal arrangement.

Throughout, $\norm{\cdot}$ denotes the Euclidean norm, $\abs{x}_1 = \sum_{j=1}^d \abs{x_j}$, $\log^+ r = \max(\log r, 0)$, and $(u)_+ = \max(u,0)$. Unless indicated by subscripts, constants implicit in $O(\cdot)$ are independent of the large parameter $T$ (and may depend on the fixed configuration data); in Theorem~\ref{thm:stability} and Section~\ref{sec:recovery}, $O_d(\cdot)$ and $\ll_d$ depend only on the dimension $d$.

\medskip
\noindent\textbf{AI statement.}
The idea behind this paper came to the author independently, during Shaoming Guo's seminar at Nankai University. The talks there treated the joints problem and related questions in incidence geometry by algebraic and combinatorial methods, leading to incidence theorems such as the Szemer\'edi--Trotter theorem. The author's own approach was different. It seemed to him that there should be a proof through capacity and nonlinear elliptic equations, whose linear counterparts are tied to Brownian motion. The joints condition asks for a capacity at every joint; envelopes are the usual way to use information at every point at once; and the Monge--Amp\`ere equation, which is closely tied to the isoperimetric inequality, is made for exactly this kind of problem. The connection suggested itself because the author had studied both incidence geometry and nonlinear elliptic equations.

The author proposed the projection and isoperimetric approach and supplied research notes from July 2026. OpenAI's ChatGPT developed most of the mathematical arguments, including the obstacle construction, the harmonic comparisons, the stability estimates, and the original gap argument now in~\cite{Hu}; it also drafted most of the first version of the text and helped check proofs, calculations, and references. Anthropic's Claude was then used to reorganize and polish the exposition, draw the figures, and check the mathematics and the references line by line. The author has checked and understood the entire proof and takes full responsibility for the contents of this paper.

\medskip
\noindent\textbf{Acknowledgements.}
The author thanks Shaoming Guo for his seminar and his encouragement. When the author asked whether a projection argument together with an isoperimetric inequality could explain the sharp constant for joints, Professor Guo thought it was a good question, and his response encouraged the author to pursue it. A first attempt in July 2026 produced a covering built from polynomial coefficients; the question of how to construct the projection directly led to the present paper.

% ============================================================================
\section{The plurisubharmonic envelope and contact slopes}\label{sec:envelope}
% ============================================================================

We need a measure of fixed total mass whose density at each joint is simple in the frame chosen there. We construct it for any finite nonempty set $\cJ \subset \C^d$ with an invertible complex $d \times d$ matrix $F_p$ at each point. Later the columns of $F_p$ will point along the selected lines at $p$; their lengths are left free, which will matter in Section~\ref{sec:loss}.

Fix real parameters $a_p \in \R$ and positive parameters $r_p > 0$ for $p \in \cJ$. For a large parameter $T > 0$, define
\[
\delta_p = e^{-r_p T}, \qquad
A_p(z) = p + \delta_p F_p z, \qquad
Q_p(Z) = -a_p T + \norm{A_p^{-1}(Z)}^2, \qquad
Q(Z) = \min_{p \in \cJ} Q_p(Z).
\]
The parameters $a_p$ and $r_p$ govern the depth and radius of each quadratic obstacle. Consider the global envelope
\begin{equation}\label{eq:envelope}
U(Z) = \sup\bigl\{u(Z) : u \text{ plurisubharmonic on } \C^d,\ u \le Q,\ u(W) \le \log^+\norm{W} + O_u(1)\bigr\},
\end{equation}
and write $E_p = \{Z \in \C^d : U(Z) = Q_p(Z)\}$ for the local contact sets, suppressing $T$ from the notation.

We normalize $\ddc = \frac{i}{\pi}\partial\bar\partial$. For a $C^{1,1}_{\mathrm{loc}}$ plurisubharmonic function $u$, its complex Monge--Amp\`ere measure is
\[
\MA(u) = (\ddc u)^d = d!\left(\frac{2}{\pi}\right)^d \det(u_{j\bar l})\,\dd V_{2d},
\]
where $(u_{j\bar l})$ is the complex Hessian, defined almost everywhere. See~\cite{BT76} for the general theory; for a $C^{1,1}$ obstacle of suitable growth, Berman~\cite[Proposition~2.1 and~(2.6)]{Ber09} establishes the almost-everywhere identity on the contact set. Since our obstacle $Q = \min_p Q_p$ can have corners, we give a direct proof in our normalization.

\begin{lemma}\label{lem:envelope}
The envelope $U$ is plurisubharmonic and belongs to $C^{1,1}_{\mathrm{loc}}(\C^d)$. Its Monge--Amp\`ere measure $\MA(U)$ has total mass $1$ and is supported on $\bigcup_{p \in \cJ} E_p$. For all sufficiently large $T$ the sets $E_p$ are pairwise disjoint, and on $A_p^{-1}(E_p)$ one has the equality of restricted measures
\begin{equation}\label{eq:pullback}
A_p^*\MA(U) = (\ddc\norm{z}^2)^d.
\end{equation}
\end{lemma}

\begin{proof}
Set $P(Z) = \frac{1}{2}\log(1 + \norm{Z}^2)$. Because $Q(Z) \to +\infty$ as $\norm{Z} \to \infty$, the function $P - C_T$ is admissible for $C_T$ sufficiently large. Every competitor satisfies $u(A_p(z)) + a_p T \le \norm{z}^2 \le 1$ on $\{\norm{z} \le 1\}$. Restricting $u \circ A_p$ to any complex line through the origin in the $z$-coordinates and subtracting $\log\abs{\zeta}$ outside the unit circle yields a subharmonic function bounded above near infinity; by the maximum principle,
\begin{equation}\label{eq:local-growth}
U(A_p(z)) + a_p T \le 1 + \log^+\norm{z} \qquad (z \in \C^d).
\end{equation}
In particular, $U = P + O_T(1)$ on $\C^d$.

For regularity, put $B_T = \max_{p \in \cJ} \norm{\delta_p^{-1} F_p^{-1}}_{\op}^2$. For any two competitors $u, v$ and any translation $h \in \C^d$, the parallelogram identity on each quadratic $Q_p$ implies that
\[
Z \longmapsto \tfrac{1}{2}\bigl(u(Z+h) + v(Z-h)\bigr) - B_T\norm{h}^2
\]
is again a competitor in~\eqref{eq:envelope}. Taking the two suprema independently shows that $U(Z) - B_T\norm{Z}^2$ is midpoint concave; combined with local boundedness, this gives concavity and continuity, and passing the submean inequality along complex lines to the supremum shows that $U$ is plurisubharmonic. In distributions, every real unit vector $e \in \C^d$ satisfies $D_e^2 U \le 2B_T$ and $D_e^2 U + D_{ie}^2 U \ge 0$. Applying the upper bound to $ie$ gives the matching lower bound $D_e^2 U \ge -2B_T$, so all real second derivatives are locally uniformly bounded and $U \in C^{1,1}_{\mathrm{loc}}(\C^d)$.

At a point $Z_0 \in \{U < Q\}$ where $U$ is twice differentiable, suppose the complex Hessian $(U_{j\bar l}(Z_0))$ is positive definite, and let $P_2$ be the second-order real Taylor polynomial of $U$ at $Z_0$. For small fixed $\varepsilon > 0$, the function $h_\rho(Z) = P_2(Z) - \varepsilon\norm{Z - Z_0}^2 + \frac{1}{2}\varepsilon\rho^2$ is plurisubharmonic. For sufficiently small $\rho > 0$, it lies below $U$ on the sphere $\norm{Z - Z_0} = \rho$, below $Q$ throughout the ball $\norm{Z - Z_0} \le \rho$, and strictly above $U$ at $Z_0$. Replacing $U$ by $\max(U, h_\rho)$ on the ball contradicts maximality of $U$, so $\det(U_{j\bar l}) = 0$ almost everywhere off $\bigcup_p E_p$.

By~\eqref{eq:local-growth}, any $z \in A_p^{-1}(E_p)$ satisfies $\norm{z}^2 \le 1 + \log^+\norm{z}$, forcing $\norm{z} \le 1$. Thus $E_p \subset A_p(\{\norm{z} \le 1\})$, and these images are pairwise disjoint for large $T$. On $E_p$, the gradient of the nonnegative $C^{1,1}_{\mathrm{loc}}$ function $Q_p - U$ vanishes, so its derivative vanishes at almost every density point of $E_p$. Hence the real Hessians of $U$ and $Q_p$, and so also their complex Hessians, agree almost everywhere on $E_p$, and pulling back by the holomorphic affine map $A_p$ yields~\eqref{eq:pullback}.

Finally, to compute the total mass, observe that if $f, g \in C^{1,1}_{\mathrm{loc}}$ are plurisubharmonic and agree near $\partial B_R$, then $\int_{B_R}\MA(f) = \int_{B_R}\MA(g)$: for smooth functions this follows via Stokes' theorem from
\[
(\ddc f)^d - (\ddc g)^d = \ddc\biggl((f - g)\sum_{j=0}^{d-1} (\ddc f)^j \wedge (\ddc g)^{d-1-j}\biggr),
\]
and mollification passes the identity to $C^{1,1}_{\mathrm{loc}}$. Let $\widetilde{\max}(a,b)$ be a smooth plurisubharmonicity-preserving maximum obtained by convolving $\abs{a-b}$ in $\max(a,b) = (a+b+\abs{a-b})/2$ with an even smooth probability kernel supported in $(-1,1)$, so $\widetilde{\max}(a,b) = \max(a,b)$ whenever $\abs{a-b} > 1$. Fix $R > 0$ and $\varepsilon \in (0,1)$. Since $U = P + O_T(1)$, we may pick $C > 0$ so that $(1-\varepsilon)P + C > U + 1$ on $B_R$ while $U > (1-\varepsilon)P + C + 1$ near infinity. Comparing $\widetilde{\max}(U, (1-\varepsilon)P + C)$ with $U$ on a large ball gives
\[
\int_{\C^d} \MA(U) \ge (1-\varepsilon)^d \int_{B_R} \MA(P).
\]
Similarly, arranging $U > (1+\varepsilon)P - C + 1$ on $B_R$ and comparing the smooth maximum with $(1+\varepsilon)P - C$ near infinity yields $\int_{B_R} \MA(U) \le (1+\varepsilon)^d \int_{\C^d} \MA(P)$. Since $\MA(P) = d!\,\pi^{-d}(1 + \norm{Z}^2)^{-d-1}\,\dd V_{2d}$ integrates to $1$, letting $R \to \infty$ and $\varepsilon \downarrow 0$ finishes the proof.
\end{proof}

\subsection{Squared radii and logarithmic slopes}\label{subsec:slopes}
Write $z_j = \rho_j e^{i\theta_j}$ and $x_j = 2\rho_j^2$, and let $\sigma$ be probability Haar measure on $\T^d = (\R/2\pi\Z)^d$. By Lemma~\ref{lem:envelope} and~\eqref{eq:pullback}, the pullback contact measure takes the form
\begin{equation}\label{eq:polar-measure}
A_p^*\MA(U)\big|_{A_p^{-1}(E_p)} = d!\left(\frac{2}{\pi}\right)^d \prod_{j=1}^d \rho_j\,\dd\rho_j\,\dd\theta_j = d!\,\dd x\,\dd\sigma(\theta).
\end{equation}
Let $\cE_{p,T} \subset \R_{\ge 0}^d \times \T^d$ be the set of pairs $(x,\theta)$ for which $A_p\bigl((\sqrt{x_j/2}\, e^{i\theta_j})_{j=1}^d\bigr) \in E_p$. Summing~\eqref{eq:polar-measure} over the disjoint sets $E_p$ gives
\begin{equation}\label{eq:mass-identity}
\sum_{p \in \cJ} \int_{\cE_{p,T}} \dd x\,\dd\sigma(\theta) = \frac{1}{d!}.
\end{equation}
After dividing by $d!$, the projected density at $p$ with respect to $\dd x$ is precisely the angular fraction
\[
\sigma\bigl\{\theta \in \T^d : (x,\theta) \in \cE_{p,T}\bigr\} \le 1.
\]
The determinant of $F_p$ has already canceled in~\eqref{eq:pullback}; the remaining factor records only the fraction of phases at which contact occurs.

To restrict the range of $x$, we interpret the same coordinates as convex slopes. Set
\[
v_p(z) = U(A_p(z)) + a_p T, \qquad
M_p(y) = \max_{\abs{z_j} \le e^{y_j},\, 1 \le j \le d} v_p(z) \qquad (y \in \R^d).
\]
By the one-variable maximum principle in each coordinate, the maximum may be taken on the distinguished boundary $\abs{z_j} = e^{y_j}$. Moreover, $M_p$ is convex on $\R^d$: for fixed $b, c \in \R^d$ and angles $\theta_j$, the function $\zeta \mapsto v_p\bigl((\exp(b_j + \zeta(c_j - b_j) + i\theta_j))_{j=1}^d\bigr)$ is bounded and subharmonic on the strip $0 < \operatorname{Re}\zeta < 1$, so the Hadamard three-lines inequality gives convexity after maximizing over the angles.

\begin{lemma}[Contact slopes]\label{lem:slopes}
Let $\Delta_d = \{x \in \R_{\ge 0}^d : \abs{x}_1 \le 1\}$. For every $(x,\theta) \in \cE_{p,T}$,
\begin{equation}\label{eq:slopes}
x \cdot s \le M_p(s) \qquad (s \in \R^d),
\qquad\text{and}\qquad x \in \Delta_d.
\end{equation}
The same assertion holds after any unitary change in the local coordinates, with the squared radii recomputed in the new coordinates.
\end{lemma}

\begin{proof}
At a contact point $z \in A_p^{-1}(E_p)$ with no zero coordinate, put $y_j = \log\abs{z_j} \le 0$. We have $M_p(s) \le \sum_{j=1}^d e^{2s_j}$ for all $s \in \R^d$, with equality at $s = y$. Any subgradient of the convex function $M_p$ at $y$ must therefore coincide with the gradient of this smooth upper bound, namely $x = (2e^{2y_1},\dots,2e^{2y_d})$. Hence
\[
M_p(s) \ge M_p(y) + x \cdot (s - y) = \sum_{j=1}^d e^{2y_j}(1 - 2y_j) + x \cdot s \ge x \cdot s.
\]
If some coordinates vanish, restrict first to the coordinate subspace of nonzero coordinates and note that the full maximum dominates the restricted one; at $z = 0$ the bound reduces to $0 = v_p(0) \le M_p(s)$. Taking $s = t\one$ in~\eqref{eq:slopes} and letting $t \to \infty$ in~\eqref{eq:local-growth} yields $\abs{x}_1 \le 1$. Unitary invariance is immediate because $\norm{z}^2$, $Q_p$, and $U$ are invariant under unitary changes of local coordinates.
\end{proof}

% ============================================================================
\section{Line capacity via harmonic comparison in variable tubes}\label{sec:capacity}
% ============================================================================

Now take the columns of each $F_p$ along the selected lines $\ell_{p,1},\dots,\ell_{p,d}$ at $p$. Fix a contact $(x,\theta) \in \cE_{p,T}$ and a line $\ell = \ell_{p,i}$. The contact determines two numbers, $\lambda = r_p\abs{x}_1 - a_p$ and the transverse slope $\tau = \abs{x}_1 - x_i$, and we use this one pair to bound the contributions of \emph{all} the selected joints on $\ell$.

\begin{theorem}[Line capacity]\label{thm:capacity}
Given $a_p \in \R$ and $r_p > 0$ for $p \in \cJ$, let $P_p$ consist of the points $x \in \Delta_d$ satisfying the following inequality for each $1 \le i \le d$: setting $\ell = \ell_{p,i}$, $\lambda = r_p\abs{x}_1 - a_p$, and $\tau = \abs{x}_1 - x_i$, require
\begin{equation}\label{eq:capacity-ineq}
\tau + \sum_{q \sim \ell} \left(\frac{\lambda + a_q}{r_q} - \tau\right)_+ \le 1.
\end{equation}
Then
\begin{equation}\label{eq:capacity-vol}
\sum_{p \in \cJ} \vol_d(P_p) \ge \frac{1}{d!}.
\end{equation}
\end{theorem}

The summand at $q = p$ in~\eqref{eq:capacity-ineq} is $x_i$; together with $\tau$, it accounts for $\abs{x}_1$ of the unit budget on $\ell$, leaving at most $1 - \abs{x}_1$ for the remaining points of $\ell$. To prove Theorem~\ref{thm:capacity}, we first bound the sum over any subset $I \ni p$ by comparing $U$ on a variable tube around $\ell$ against two harmonic functions, and then select $I$ according to the signs of the summands.

\subsection{Comparison in a variable tube}\label{subsec:tube}
Along $\ell = \ell_{p,i}$, two boundary conditions must be enforced at each joint $q$: the height must stay below $-a_q T + O(1)$, and the transverse tube radius must stay within a fixed multiple of $\delta_q$. We control these two quantities by a pair of harmonic functions.

Parametrize the complex line by $L(t) = p + t F_p e_i$, with $L(t_q) = q$ for $q \sim \ell$ (so $t_p = 0$). Fix any subset $I \subset \{q \in \cJ : q \sim \ell\}$ containing $p$, and put $k = \abs{I} \ge 1$. Define
\[
D_I = \sum_{q \in I} \frac{1}{r_q}, \qquad
c_I = \frac{1 - \sum_{q \in I} a_q/r_q}{D_I}, \qquad
h_I = \frac{k - 1}{D_I},
\]
and, for each $q \in I$,
\[
\beta_q = \frac{a_q + c_I}{r_q}, \qquad
\gamma_q = 1 - \frac{h_I}{r_q}.
\]
Both lists of coefficients sum to $1$. On the exterior of the disjoint discs $\abs{t - t_q} \le \delta_q$ ($q \in I$), set
\begin{equation}\label{eq:gH}
g(t) = c_I T + \sum_{q \in I} \beta_q \log\abs{t - t_q}, \qquad
H(t) = -h_I T + \sum_{q \in I} \gamma_q \log\abs{t - t_q}.
\end{equation}
On the $q$-th boundary circle $\abs{t - t_q} = \delta_q$, their values are $-a_q T + O(1)$ and $\log\delta_q + O(1)$, respectively, explaining the choice of coefficients.

\begin{lemma}\label{lem:tube}
For any fixed $C > 0$, on $\C \setminus \bigcup_{q \in I} \{t : \abs{t - t_q} < \delta_q\}$ we have
\begin{equation}\label{eq:tube}
\max_{\norm{w} \le C} U\bigl(L(t) + e^{H(t)} w\bigr) \le g(t) + O_C(1), \qquad w \in \C^d.
\end{equation}
\end{lemma}

\begin{proof}
Locally choose a harmonic conjugate $\widetilde{H}$ of $H$. Replacing $e^H$ by the holomorphic function $e^{H + i\widetilde{H}}$ leaves the maximum unchanged because the ball $\{\norm{w} \le C\}$ is invariant under multiplication by unit phases. Continuity follows from compactness of the ball. At the center of any small test disc, fixing a maximizing $w$ in the holomorphic parametrization, applying the submean inequality of $U$, and then taking the maximum on the boundary shows that the left-hand side of~\eqref{eq:tube} minus $g$ is a single-valued subharmonic function.

On the $q$-th boundary circle, every tested point $L(t) + e^{H(t)} w$ lies within $O_C(\delta_q)$ of $q$, so~\eqref{eq:local-growth} in the $q$-th frame supplies the uniform bound $-a_q T + O_C(1) = g(t) + O_C(1)$. Near infinity both $g$ and $H$ equal $\log\abs{t} + O_T(1)$, so logarithmic growth of $U$ bounds the difference above there and infinity is a removable singularity. The maximum principle on the complement of the discs in $\PP^1$ yields~\eqref{eq:tube}, regardless of the signs of $\beta_q$ and $\gamma_q$.
\end{proof}

Figure~\ref{fig:tube} shows the variable tube of Lemma~\ref{lem:tube}: pinched to $O(\delta_q)$ at every excised boundary circle and widening smoothly to radius $\asymp \delta_p e^{\gamma_p u}$ on the test circle $\abs{t} = \delta_p e^u$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, scale=0.94, every node/.style={font=\small}]
  \draw[figGray, dashed, line width=0.65pt] (-0.5, 0) -- (11.3, 0);
  \node[right, font=\footnotesize, figGray] at (11.3, 0) {$L(t) = p + t F_p e_i$};

  \fill[figSky, opacity=0.72]
    (0.0, 1.48)
      .. controls (0.75, 1.22) and (1.20, 0.42) .. (1.6, 0.30)
      .. controls (2.25, 0.48) and (2.95, 1.22) .. (3.95, 1.45)
      .. controls (4.95, 1.45) and (5.80, 0.55) .. (6.4, 0.32)
      .. controls (7.00, 0.55) and (7.55, 1.25) .. (8.20, 1.34)
      .. controls (8.85, 1.25) and (9.40, 0.52) .. (9.9, 0.28)
      .. controls (10.35, 0.45) and (10.75, 1.15) .. (11.1, 1.48)
    -- (11.1, -1.48)
      .. controls (10.75, -1.15) and (10.35, -0.45) .. (9.9, -0.28)
      .. controls (9.40, -0.52) and (8.85, -1.25) .. (8.20, -1.34)
      .. controls (7.55, -1.25) and (7.00, -0.55) .. (6.4, -0.32)
      .. controls (5.80, -0.55) and (4.95, -1.45) .. (3.95, -1.45)
      .. controls (2.95, -1.22) and (2.25, -0.48) .. (1.6, -0.30)
      .. controls (1.20, -0.42) and (0.75, -1.22) .. (0.0, -1.48) -- cycle;

  \draw[figBlue, line width=0.95pt]
    (0.0, 1.48)
      .. controls (0.75, 1.22) and (1.20, 0.42) .. (1.6, 0.30)
      .. controls (2.25, 0.48) and (2.95, 1.22) .. (3.95, 1.45)
      .. controls (4.95, 1.45) and (5.80, 0.55) .. (6.4, 0.32)
      .. controls (7.00, 0.55) and (7.55, 1.25) .. (8.20, 1.34)
      .. controls (8.85, 1.25) and (9.40, 0.52) .. (9.9, 0.28)
      .. controls (10.35, 0.45) and (10.75, 1.15) .. (11.1, 1.48);
  \draw[figBlue, line width=0.95pt]
    (0.0, -1.48)
      .. controls (0.75, -1.22) and (1.20, -0.42) .. (1.6, -0.30)
      .. controls (2.25, -0.48) and (2.95, -1.22) .. (3.95, -1.45)
      .. controls (4.95, -1.45) and (5.80, -0.55) .. (6.4, -0.32)
      .. controls (7.00, -0.55) and (7.55, -1.25) .. (8.20, -1.34)
      .. controls (8.85, -1.25) and (9.40, -0.52) .. (9.9, -0.28)
      .. controls (10.35, -0.45) and (10.75, -1.15) .. (11.1, -1.48);

  \fill[figBlush] (1.6, 0) circle (0.30);
  \draw[figWarm, line width=0.9pt] (1.6, 0) circle (0.30);
  \fill[figNavy] (1.6, 0) circle (1.6pt);
  \node[below, font=\scriptsize, figNavy] at (1.6, -0.38) {$t_p = 0$};

  \fill[figBlush] (6.4, 0) circle (0.32);
  \draw[figWarm, line width=0.9pt] (6.4, 0) circle (0.32);
  \fill[figNavy] (6.4, 0) circle (1.6pt);
  \node[below, font=\scriptsize, figNavy] at (6.4, -0.40) {$t_{q_1}$};
  \node[above, font=\scriptsize, figWarm] at (6.4, 1.82) {$\abs{t-t_{q_1}} = \delta_{q_1}$};
  \draw[->, figWarm, line width=0.55pt] (6.4, 1.78) -- (6.4, 0.37);

  \fill[figBlush] (9.9, 0) circle (0.28);
  \draw[figWarm, line width=0.9pt] (9.9, 0) circle (0.28);
  \fill[figNavy] (9.9, 0) circle (1.6pt);
  \node[below, font=\scriptsize, figNavy] at (9.9, -0.36) {$t_{q_2}$};
  \node[above, font=\scriptsize, figWarm] at (9.9, 1.82) {$\abs{t-t_{q_2}} = \delta_{q_2}$};
  \draw[->, figWarm, line width=0.55pt] (9.9, 1.78) -- (9.9, 0.33);

  \draw[figNavy, densely dashed, line width=0.9pt] (1.6, 0) circle (1.42);
  \draw[figTeal, line width=1.1pt] (3.02, -1.24) -- (3.02, 1.24);
  \draw[<->, figTeal, line width=0.8pt] (3.24, 0) -- (3.24, 1.24);
  \node[right, font=\scriptsize, figTeal, align=left] at (3.28, 0.56) {transverse\\ $\asymp \delta_p e^{\gamma_p u}$};

  \draw[->, figNavy, line width=0.7pt] (1.6, 0) -- ++(135:1.42);
  \node[above left, font=\scriptsize, figNavy] at (0.65, 1.48) {$\abs{t} = \delta_p e^u$};

  \node[font=\scriptsize, figGray] at (8.20, 1.56) {tube radius $e^{H(t)}$};
  \node[font=\scriptsize, figWarm] at (6.4, -1.72) {boundary circles: $e^{H(t)} = O(\delta_q)$, $U \le -a_q T + O(1)$};
\end{tikzpicture}
\caption{The variable-radius harmonic tube $L(t) + e^{H(t)} w$ along a complex line $\ell$. On each boundary circle $\abs{t - t_q} = \delta_q$, the tube pinches to $O(\delta_q)$; on the test circle $\abs{t} = \delta_p e^u$, the transverse radius expands to $\asymp \delta_p e^{\gamma_p u}$ at height $g(t) = -a_p T + \beta_p u + O(1)$.}
\label{fig:tube}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:capacity}]
Let $u = r_p T/2$. On the circle $\abs{t} = \delta_p e^u$ we have
\[
g(t) = -a_p T + \beta_p u + O(1), \qquad
H(t) = \log\delta_p + \gamma_p u + O(1).
\]
In particular $e^{H(t)} \ge c\,\delta_p e^{\gamma_p u}$ on this circle for some $c > 0$ independent of $T$. Choose $C$ in Lemma~\ref{lem:tube} large enough to accommodate every transverse displacement $\delta_p \sum_{j \ne i} z_j F_p e_j$ with $\abs{z_j} \le e^{\gamma_p u}$. For each fixed transverse displacement, $t \mapsto U(\cdots)$ is subharmonic on the full longitudinal disc $\abs{t} \le \delta_p e^u$, so the maximum principle yields
\begin{equation}\label{eq:Mp-line}
M_p\bigl(u e_i + \gamma_p u (\one - e_i)\bigr) \le \beta_p u + O(1).
\end{equation}
The same argument holds whenever $u/T$ stays in a compact subinterval of $(0, r_p)$. Applying the contact-slope bound~\eqref{eq:slopes} and dividing by $u$ gives
\begin{equation}\label{eq:slope-cut}
x_i + \gamma_p \tau \le \beta_p + O(T^{-1}).
\end{equation}
Multiplying~\eqref{eq:slope-cut} by $r_p D_I$ and rearranging yields
\[
\tau + \sum_{q \in I} \left(\frac{\lambda + a_q}{r_q} - \tau\right) \le 1 + O(T^{-1}).
\]
Choose $I$ to consist of $p$ together with all $q \sim \ell$ satisfying $(\lambda + a_q)/r_q > \tau$. Because the $q = p$ summand is $x_i \ge 0$, this produces precisely~\eqref{eq:capacity-ineq} up to $O(T^{-1})$; since there are finitely many triples $(p, i, I)$, the error is uniform even though $I$ depends on $x$.

Let $P_p(\eta)$ be the subset of $\Delta_d$ obtained by replacing the right-hand side of~\eqref{eq:capacity-ineq} with $1 + \eta$. For a fixed $C' > 0$, every contact at $p$ projects into $P_p(C'/T)$, so~\eqref{eq:mass-identity} gives $\frac{1}{d!} \le \sum_p \vol_d P_p(C'/T)$. As $T \to \infty$, the compact sets $P_p(C'/T)$ decrease to $P_p$, and continuity of volume from above proves~\eqref{eq:capacity-vol}.
\end{proof}

\begin{remark}[Comparison with the polynomial method]\label{rem:poly-dict}
The positive parts in~\eqref{eq:capacity-ineq} admit a direct polynomial interpretation. For a nonzero polynomial $f$ of degree at most $n \ge 1$, pick $p \in \cJ$ minimizing $r_p \ord_p(f)/n - a_p$, let $\lambda$ be this minimum, and pick a monomial in the lowest nonzero homogeneous part of $f$ at $p$ in the selected frame, with normalized exponent vector $x \in \Delta_d$. For the $i$-th line $\ell$, the coefficient of the corresponding transverse monomial (of degree $n\tau$) is a nonzero univariate polynomial on $\ell$ of degree at most $n(1-\tau)$ vanishing at each $q \sim \ell$ to order at least $(\ord_q(f) - n\tau)_+$. Since $\ord_q(f)/n \ge (\lambda + a_q)/r_q$, counting roots gives~\eqref{eq:capacity-ineq}. The line constraint uses only $x$. For Theorem~\ref{thm:loss} we shall impose one more constraint on $(x,\theta)$, before the angles are integrated out in~\eqref{eq:mass-identity}.
\end{remark}

% ============================================================================
\section{Homogeneous and finite bounds}\label{sec:bounds}
% ============================================================================

We now extract both the sharp homogeneous bound of Yu and Zhao and the exact finite bound of Chao and Yu from Theorem~\ref{thm:capacity}.

\subsection{Additive box allocations and the homogeneous bound}\label{subsec:homogeneous}
Give each used line one unit of length to divide among its selected joints via an additive allocation $b_{p,\ell} = a_p + c_\ell \ge 0$ satisfying $\sum_{p \sim \ell} b_{p,\ell} = 1$. Yu and Zhao~\cite[Lemma~2.3]{YZ23} proved that the resulting boxes $B_p = \prod_{i=1}^d [0, b_{p,\ell_{p,i}}]$ have total volume at least $1/d!$. Our capacity theorem recovers this bound with strict inequality, which we will also use in Appendix~\ref{app:real-boxes}.

Write $k_\ell = \#\{p : p \sim \ell\}$. Setting $r_p = 1$ for every $p$ and taking all selected points of $\ell$ in~\eqref{eq:gH} gives $c_I = c_\ell$, $\beta_p = b_{p,\ell}$, and $\gamma_p = 1/k_\ell$ in~\eqref{eq:slope-cut}. Define
\[
K_p = \biggl\{x \in \Delta_d : x_i + \frac{1}{k_{\ell_{p,i}}}\sum_{j \ne i} x_j \le b_{p,\ell_{p,i}} \ \ (1 \le i \le d)\biggr\}.
\]
Figure~\ref{fig:Kp} displays the three-dimensional geometry of $K_p$ inside $B_p$ when $k_\ell = 4$ and $b_{p,\ell} = 1/4$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, scale=0.96, every node/.style={font=\small}]
  % Panel (a): 3D orthographic view of K_p inside [0,1/4]^3
  \begin{scope}[shift={(0,0.05)}]
    \node[font=\footnotesize\bfseries, figNavy] at (1.85, 3.88) {(a) Truncated body $K_p \subset [0,\frac{1}{4}]^3$};
    \coordinate (O)    at (0.45, 0.65);
    \coordinate (X1)   at ($(O) + (1.95, -0.40)$);
    \coordinate (X2)   at ($(O) + (1.02,  0.72)$);
    \coordinate (X3)   at ($(O) + (0.00,  1.95)$);
    \coordinate (X12)  at ($(X1) + (X2) - (O)$);
    \coordinate (X13)  at ($(X1) + (X3) - (O)$);
    \coordinate (X23)  at ($(X2) + (X3) - (O)$);
    \coordinate (X123) at ($(X12) + (X3) - (O)$);

    \coordinate (V12)  at ($(O) + 0.8*(X1) - 0.8*(O) + 0.8*(X2) - 0.8*(O)$);
    \coordinate (V13)  at ($(O) + 0.8*(X1) - 0.8*(O) + 0.8*(X3) - 0.8*(O)$);
    \coordinate (V23)  at ($(O) + 0.8*(X2) - 0.8*(O) + 0.8*(X3) - 0.8*(O)$);
    \coordinate (V123) at ($(O) + 0.6667*(X1) - 0.6667*(O) + 0.6667*(X2) - 0.6667*(O) + 0.6667*(X3) - 0.6667*(O)$);

    \draw[figGray, dashed, line width=0.6pt] (O) -- (X2);
    \draw[figGray, dashed, line width=0.6pt] (X2) -- (X12) -- (X123) -- (X23) -- (X2);
    \draw[figGray, dashed, line width=0.6pt] (X1) -- (X12);
    \draw[figGray, dashed, line width=0.6pt] (X1) -- (X13) -- (X123);
    \draw[figGray, dashed, line width=0.6pt] (X3) -- (X13);
    \draw[figGray, dashed, line width=0.6pt] (X3) -- (X23);

    \fill[figSky, opacity=0.85] (O) -- (X1) -- (V13) -- (X3) -- cycle;
    \fill[figBlue!28, opacity=0.88] (X3) -- (V13) -- (V123) -- (V23) -- cycle;
    \fill[figBlue!45, opacity=0.82] (X1) -- (V12) -- (V123) -- (V13) -- cycle;
    \fill[figBlue!18, opacity=0.65] (X2) -- (V12) -- (V123) -- (V23) -- cycle;

    \draw[figNavy, line width=0.85pt] (O) -- (X1) -- (V12) -- (V123) -- (V13) -- (X1);
    \draw[figNavy, line width=0.85pt] (O) -- (X3) -- (V13);
    \draw[figNavy, line width=0.85pt] (X3) -- (V23) -- (V123);
    \draw[figNavy, densely dotted, line width=0.7pt] (X2) -- (V12);
    \draw[figNavy, densely dotted, line width=0.7pt] (X2) -- (V23);

    \draw[->, figWarm, line width=0.85pt] (X123) -- (V123);
    \fill[figWarm] (V123) circle (1.7pt);
    \fill[figGray] (X123) circle (1.3pt);
    \node[above right, font=\scriptsize, figGray] at ($(X123)+(-0.18,0.03)$) {$(\frac{1}{4},\frac{1}{4},\frac{1}{4})$};
    \node[right, font=\scriptsize, figWarm] at ($(V123)+(0.42,-0.25)$) {$(\frac{1}{6},\frac{1}{6},\frac{1}{6})$};
    \draw[->, figWarm, line width=0.5pt] ($(V123)+(0.40,-0.23)$) -- ($(V123)+(0.06,-0.04)$);

    \node[below, font=\scriptsize, figNavy] at ($(X1)+(0.04,-0.03)$) {$x_1$};
    \node[left, font=\scriptsize, figNavy] at ($(X3)+(-0.04,0.04)$) {$x_3$};
    \node[right, font=\scriptsize, figGray] at ($(X2)+(0.04,-0.05)$) {$x_2$};
  \end{scope}

  % Panel (b): Section x3 = 0
  \begin{scope}[shift={(5.75,0.45)}, scale=8.2]
    \node[font=\footnotesize\bfseries, figNavy] at (0.145, 0.423) {(b) Section $x_3 = 0$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0.31,0) node[right, font=\scriptsize] {$x_1$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0,0.31) node[left, font=\scriptsize] {$x_2$};
    \draw[figGray, dashed, line width=0.6pt] (0.25,0) -- (0.25,0.25) -- (0,0.25);
    \fill[figSky] (0,0) -- (0.25,0) -- (0.20,0.20) -- (0,0.25) -- cycle;
    \draw[figNavy, line width=0.9pt] (0,0) -- (0.25,0) -- (0.20,0.20) -- (0,0.25) -- cycle;
    \fill[figNavy] (0.20,0.20) circle (0.005);
    \node[below left, font=\scriptsize, figNavy] at (0.205, 0.195) {$(\frac{1}{5},\frac{1}{5})$};
    \node[below, font=\scriptsize, figGray] at (0.25, -0.008) {$\frac{1}{4}$};
    \node[left, font=\scriptsize, figGray] at (-0.006, 0.25) {$\frac{1}{4}$};
    \node[below left, font=\scriptsize, figGray] at (0,0) {$0$};
  \end{scope}

  % Panel (c): Section x3 = 1/6
  \begin{scope}[shift={(10.05,0.45)}, scale=8.2]
    \node[font=\footnotesize\bfseries, figNavy] at (0.145, 0.423) {(c) Section $x_3 = \frac{1}{6}$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0.31,0) node[right, font=\scriptsize] {$x_1$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0,0.31) node[left, font=\scriptsize] {$x_2$};
    \draw[figGray, dashed, line width=0.6pt] (0.25,0) -- (0.25,0.25) -- (0,0.25);
    \fill[figSky] (0,0) -- (0.20833,0) -- (0.16667,0.16667) -- (0,0.20833) -- cycle;
    \draw[figNavy, line width=0.9pt] (0,0) -- (0.20833,0) -- (0.16667,0.16667) -- (0,0.20833) -- cycle;
    \draw[figWarm, densely dashed, line width=0.8pt] (0.06, 0.27333) -- (0.27333, 0.06);
    \fill[figWarm] (0.16667,0.16667) circle (0.0055);
    \node[below left, font=\scriptsize, figNavy] at (0.168, 0.160) {$(\frac{1}{6},\frac{1}{6})$};
    \node[above right, font=\scriptsize, figWarm] at (0.172, 0.172) {$x_1{+}x_2{=}\frac{1}{3}$};
    \node[below, font=\scriptsize, figGray] at (0.258, -0.008) {$\frac{1}{4}$};
    \node[below, font=\scriptsize, figNavy] at (0.195, -0.008) {$\frac{5}{24}$};
    \node[left, font=\scriptsize, figGray] at (-0.006, 0.25) {$\frac{1}{4}$};
    \node[below left, font=\scriptsize, figGray] at (0,0) {$0$};
  \end{scope}
\end{tikzpicture}
\caption{The truncated capacity body $K_p \subset [0,1/4]^3$ for $d = 3$, $k_\ell = 4$, and $b_{p,\ell} = 1/4$ (volume $1/120$ vs.\ box volume $1/64$): (a) three-dimensional view showing the upper corner shaved from $(1/4,1/4,1/4)$ to $(1/6,1/6,1/6)$; (b) the slice $x_3 = 0$; (c) the slice $x_3 = 1/6$, where the third constraint $x_1 + x_2 \le 1/3$ meets $(1/6,1/6)$ tangentially.}
\label{fig:Kp}
\end{figure}

\begin{proposition}\label{prop:box-surplus}
For any additive nonnegative line allocation $b_{p,\ell} = a_p + c_\ell$ with $\sum_{p \sim \ell} b_{p,\ell} = 1$ on every selected line $\ell$,
\begin{equation}\label{eq:box-surplus}
\frac{1}{d!} \le \sum_{p \in \cJ} \vol_d(K_p) < \sum_{p \in \cJ} \vol_d(B_p).
\end{equation}
\end{proposition}

\begin{proof}
Since $P_p \subset K_p \subset B_p$, Theorem~\ref{thm:capacity} gives the first inequality. Thus at least one box has positive volume, and every positive-volume box loses a neighborhood of its upper corner $(b_{p,\ell_{p,1}},\dots,b_{p,\ell_{p,d}})$ in $K_p$.
\end{proof}

Combining~\eqref{eq:box-surplus} with the balancing step of Yu and Zhao~\cite[Lemma~2.4]{YZ23} gives the sharp homogeneous bound. Discard unused lines and work in one connected component of the selected incidence graph (with $J_0$ points and $L_0$ lines). The admissible allocations $b$ form a nonempty compact polytope (containing $b_{p,\ell} = 1/k_\ell$). Minimize $\max_p \vol_d(B_p)$ and then minimize the number of maximizing points $A = \{p : \vol_d(B_p) = W\}$. If $A$ were proper, decreasing $a_p$ by $\varepsilon$ on $A$ and increasing $c_\ell$ by $\varepsilon\,\#\{p \in A : p \sim \ell\}/k_\ell$ on each $\ell$ would remain feasible for small $\varepsilon > 0$ (since $W > 0$ by~\eqref{eq:box-surplus}), strictly reduce at least one maximizing volume by connectedness, and leave no maximizing volume larger, contradicting minimality. Hence every box in the component has volume $W$ with $J_0 W > 1/d!$.

For the unit cube $C = [0,1]^d$, Brunn--Minkowski gives $\vol_d(C + t B_p) \ge (1 + t W^{1/d})^d$ for $t \ge 0$; taking right derivatives at $t = 0$ (the arithmetic--geometric mean inequality for the side lengths) and summing over the component yields $d J_0 W^{1/d} \le \sum_p \sum_{\ell \sim p} b_{p,\ell} = L_0$. Eliminating $W$ and combining components by superadditivity of $t \mapsto t^{d/(d-1)}$ recovers the sharp homogeneous bound of~\cite{YZ23}:
\[
J \le \frac{((d-1)!)^{1/(d-1)}}{d}\, L^{d/(d-1)}.
\]

\subsection{Symmetrization of the Chao--Yu convex bodies}\label{subsec:symm}
The cuts defining $K_p$ have two coefficients, $b_{p,\ell}$ on the right and $1/k_\ell$ on the transverse sum. For the exact finite bound we want the same coefficient in both places, with enough freedom left to balance the joints. Given weights $z_p > 0$, put $a_p = r_p = 1/z_p$. The two harmonic functions in~\eqref{eq:gH} then coincide, and taking all selected points on each line gives
\begin{equation}\label{eq:beta-line}
\beta_{p,\ell} = \gamma_{p,\ell} = 1 - \frac{(k_\ell - 1) z_p}{\sum_{q \sim \ell} z_q}.
\end{equation}
For $\beta = (\beta_1,\dots,\beta_d)$ with $\beta_i \le 1$, define
\[
S(\beta) = \biggl\{x \in \Delta_d : x_i + \beta_i \sum_{j \ne i} x_j \le \beta_i \ \ (1 \le i \le d)\biggr\}.
\]
Applying the full-line cuts of Theorem~\ref{thm:capacity} reproduces the volume inequality of Chao and Yu~\cite[Corollary~3.8]{CY}:
\begin{equation}\label{eq:cy-vol}
\frac{1}{d!} \le \sum_{p \in \cJ} \vol_d S\bigl((\beta_{p,\ell_{p,i}})_{i=1}^d\bigr).
\end{equation}
If any $\beta_i \le 0$, rewriting the $i$-th inequality as $(1-\beta_i)x_i \le \beta_i(1-\abs{x}_1)$ forces $x_i = 0$ and $\vol_d S(\beta) = 0$.

We give a short integral proof of the symmetrization inequality of~\cite[Lemma~3.9]{CY}.

\begin{lemma}[Symmetrization]\label{lem:symm}
If $\beta_i \le 1$ for $1 \le i \le d$ and $b = d^{-1}\sum_{i=1}^d \beta_i > 0$, then
\[
\vol_d S(\beta) \le F_d(b) := \prod_{j=0}^{d-1} (b^{-1} + j)^{-1},
\]
with equality if and only if $\beta_1 = \dots = \beta_d = b$.
\end{lemma}

\begin{proof}
The case $b = 1$ forces all $\beta_i = 1$ (giving $S(\one) = \Delta_d$ and $\vol_d(\Delta_d) = 1/d! = F_d(1)$), and any nonpositive entry gives strict inequality. Assume first that $0 < \beta_i < 1$. The projective bijection $y = x/(1-\abs{x}_1)$ sends the interior of $S(\beta)$ onto the open box $\prod_{i=1}^d (0, \beta_i/(1-\beta_i))$, and its inverse $x = y/(1+\abs{y}_1)$ has Jacobian $(1+\abs{y}_1)^{-d-1}$. Substituting $d!\,(1+\abs{y}_1)^{-d-1} = \int_0^\infty t^d e^{-t(1+\abs{y}_1)}\,\dd t$ and integrating over the box yields
\begin{equation}\label{eq:laplace-vol}
d!\,\vol_d S(\beta) = \int_0^\infty e^{-t} \prod_{i=1}^d g_t(\beta_i)\,\dd t,
\qquad g_t(u) = 1 - \exp\!\left(-\frac{tu}{1-u}\right),
\end{equation}
which extends continuously to $\beta_i = 1$ with $g_t(1) = 1$ ($t > 0$).

For two entries $0 < v < u < 1$, vary them as $(u+s, v-s)$ and let $D(t)$ be the derivative of $g_t(u+s)g_t(v-s)$ at $s = 0$. Its sign agrees with that of
\[
\left(\frac{1-v}{1-u}\right)^2 \frac{\exp(tv/(1-v)) - 1}{\exp(tu/(1-u)) - 1} - 1,
\]
which decreases strictly in $t > 0$ because $a \mapsto a/(1 - e^{-ta})$ is strictly increasing on $(0,\infty)$. Hence $D(t)$ is either negative throughout or changes sign once from positive to negative at some $t_0 > 0$. On the other hand,
\[
\int_0^\infty e^{-t} g_t(u) g_t(v)\,\dd t = \frac{uv(2 - u - v)}{1 - uv}
\]
strictly decreases as $u$ and $v$ separate at fixed sum, so $\int_0^\infty e^{-t} D(t)\,\dd t < 0$. Multiplying by the positive nondecreasing factor $P(t) = \prod_{j \notin \{1,2\}} g_t(\beta_j)$ satisfies $(P(t) - P(t_0)) D(t) \le 0$ for all $t > 0$ (if $t_0$ exists), preserving $\int_0^\infty e^{-t} D(t) P(t)\,\dd t < 0$. Local exponential decay justifies differentiating under the integral sign. Pairwise averaging therefore strictly increases $\vol_d S(\beta)$ for unequal positive entries (including an endpoint $1$ by continuity and strict increase on the interior of the averaging interval). At the unique maximizer $\beta_1 = \dots = \beta_d = b$, substituting $s = \exp(-tb/(1-b))$ into~\eqref{eq:laplace-vol} evaluates the beta integral to $d!\,F_d(b)$.
\end{proof}

\subsection{Convex optimization of the weights}\label{subsec:weights}
We next give a convex proof of the balancing lemma~\cite[Lemma~3.11]{CY}, stated with a cost $D_\ell \ge 1$ per incidence object $\ell$ so that the same proposition applies to lines ($D_\ell = 1$) and curves ($D_C = \deg C$ in Section~\ref{sec:curves}). For a nonempty subset $A \subset \cJ$, write $k_\ell(A) = \#\{p \in A : p \sim \ell\}$ and put
\[
C(A) = \sum_\ell \min\{D_\ell, k_\ell(A)\}.
\]
Assume that on every nonempty restriction $A \subset \cJ$ and for every choice of positive weights $(z_p)_{p \in A}$, the volume bound~\eqref{eq:cy-vol} holds with
\begin{equation}\label{eq:beta-cost}
\beta_{p,\ell} = 1 - \frac{w_\ell z_p}{\sum_{q \in A,\, q \sim \ell} z_q},
\qquad w_\ell = (k_\ell(A) - D_\ell)_+.
\end{equation}
For lines, this holds on every restriction $A$ by~\eqref{eq:beta-line} and~\eqref{eq:cy-vol}.

\begin{proposition}\label{prop:weights}
Under the assumption above, $J = \binom{x}{d}$ with $x \ge d$ implies $C(\cJ) \ge \binom{x}{d-1}$. In case of equality, there exist positive weights $(z_p)_{p \in \cJ}$ on the whole configuration such that $\beta_{p,\ell} = 1/(x - d + 1)$ on every selected incidence.
\end{proposition}

\begin{proof}
On any restriction $A$, summing~\eqref{eq:beta-cost} over $p \sim \ell$ gives $k_\ell(A) - w_\ell = \min\{k_\ell(A), D_\ell\}$, so the average of $\sum_{\ell \sim p} \beta_{p,\ell}$ over $p \in A$ equals $C(A)/\abs{A}$ for every choice of positive weights. We seek a restriction and weights for which every joint attains this average.

Choose an inclusion-minimal nonempty $A \subset \cJ$ minimizing $C(A)/\abs{A}$. Set $n = \abs{A}$ and $\rho = C(A)/n > 0$, restrict all data to $A$, and discard untouched objects. Writing $z_p = e^{u_p}$, consider the convex functional
\[
\cF(u) = \sum_\ell w_\ell \log\biggl(\sum_{p \sim \ell} e^{u_p}\biggr) - (d - \rho)\sum_{p \in A} u_p,
\]
whose partial derivative in $u_p$ is $\rho - \sum_{\ell \sim p} \beta_{p,\ell}$. Since $\sum_\ell w_\ell = (d - \rho)n$, adding a constant to all $u_p$ leaves $\cF$ unchanged. Normalize $\max_{p \in A} u_p = 0$, and put $A_t = \{p \in A : -u_p > t\}$ and $I_\ell = \{p \in A : p \sim \ell\}$. Applying $\log\sum_{p \sim \ell} e^{u_p} \ge \max_{p \sim \ell} u_p = -\min_{p \sim \ell}(-u_p)$ together with the layer-cake identity gives
\[
\cF(u) \ge \int_0^\infty \biggl((d - \rho)\abs{A_t} - \sum_{\ell : I_\ell \subset A_t} w_\ell\biggr)\dd t.
\]
Since $w_\ell = (k_\ell(A_t) - D_\ell)_+$ whenever $I_\ell \subset A_t$, the subtracted sum is at most $\sum_\ell (k_\ell(A_t) - D_\ell)_+ = d\abs{A_t} - C(A_t)$, so the integrand is at least $C(A_t) - \rho\abs{A_t}$. If $n > 1$, inclusion-minimality of $A$ makes $\kappa := \min_{\emptyset \ne B \subsetneq A} (C(B) - \rho\abs{B}) > 0$; because $A_t$ is proper for $t \ge 0$ and nonempty for $0 \le t < -\min_p u_p$, we get $\cF(u) \ge \kappa(-\min_p u_p)$, so a normalized minimizer exists (and for $n = 1$ every $w_\ell = 0$, so $u = 0$ minimizes $\cF \equiv 0$). By translation invariance, a normalized minimizer is a global minimizer, so its gradient vanishes and $\sum_{\ell \sim p} \beta_{p,\ell} = \rho$ at every $p \in A$.

Applying~\eqref{eq:cy-vol} on $A$, Lemma~\ref{lem:symm}, and the monotonicity of $F_d$ (with $n \le J$ and $\rho \le C(\cJ)/J$) yields
\begin{equation}\label{eq:weight-chain}
1 \le d!\,n\, F_d(\rho/d) \le d!\,J\, F_d\bigl(C(\cJ)/(dJ)\bigr).
\end{equation}
Because $d!\,F_d(1/(x-d+1)) = \binom{x}{d}^{-1} = J^{-1}$ and $F_d$ is strictly increasing on $(0,\infty)$, we obtain $C(\cJ) \ge dJ/(x - d + 1) = \binom{x}{d-1}$. Equality in~\eqref{eq:weight-chain} forces $n = J$ (so $A = \cJ$) and equality in Lemma~\ref{lem:symm} at every joint, giving $\beta_{p,\ell} = 1/(x - d + 1)$ on every selected incidence.
\end{proof}

For lines, $C(\cJ) \le L$ is the number of used lines, establishing the numerical bound of Theorem~\ref{thm:finite}. In case of equality, every line is used, and summing $\beta_{p,\ell} = 1/(x - d + 1)$ over all $k_\ell$ selected joints on $\ell$ gives $k_\ell = x - d + 1$ on every line. In particular $x = k + d - 1$ is an integer and the configuration is $k$-regular with excess $s = 0$.

% ============================================================================
\section{Angular interference and quantitative volume loss}\label{sec:loss}
% ============================================================================

Throughout this section, $d, k \ge 3$ and $(\cJ, \cL)$ is a $k$-regular configuration in $\C^d$. We prove Theorem~\ref{thm:loss}. Set $a_p = r_p = 1$ and $\delta = e^{-T}$ at every joint. By~\eqref{eq:slope-cut}, the full-line cuts confine the limiting contact slopes to
\[
S_k = \biggl\{x \in \R_{\ge 0}^d : k x_i + \sum_{j \ne i} x_j \le 1 \ \ (1 \le i \le d)\biggr\},
\]
whose volume by Lemma~\ref{lem:symm} is $V_k = \vol_d(S_k) = \frac{1}{k(k+1)\cdots(k+d-1)}$, so $1/(d!\,V_k) = \binom{k+d-1}{d}$. The surplus of available capacity over the total mass in~\eqref{eq:mass-identity} is therefore
\[
J V_k - \frac{1}{d!} = s V_k
\]
in the product measure $\dd x\,\dd\sigma$. To prove~\eqref{eq:loss}, it suffices to exclude a compact subset of $S_k \times \T^d$ of measure at least $c_d(m_p/k) V_k$ at every joint $p$ with $m_p > 0$ for all large $T$, and then pass to the limit $T \to \infty$.

\subsection{Local unitary frame adapted to a shared two-plane}\label{subsec:frame}
Fix $p \in \cJ$ with $m = m_p > 0$. Choose a line $\ell \sim p$ and a transverse direction $D \notin \cD_{p,\ell}$ in $\C^d/\dir(\ell)$ attaining $n_\ell(D) = m$. Let $\Pi$ be the affine two-plane through $\ell$ determined by $D$. There is a set $I$ of $m$ other selected joints on $\ell$ ($p \notin I$, $1 \le m \le k - 1$) at each of which $\Pi$ is spanned by $\ell$ and another selected line (these second lines may vary in direction inside $\Pi$).

Order the columns of $F_p$ so that $F_p e_1$ lies along $\ell$. Because $D \notin \cD_{p,\ell}$, any representative of $D$ in $\operatorname{span}(e_2,\dots,e_d)$ has at least two nonzero components. After permuting columns $2,\dots,d$ and rescaling them individually by complex scalars, so as to make the second and third components equal and the others arbitrarily small, we represent $D$ by a unit vector $v = \sum_{j=2}^d \nu_j e_j$ as close as desired to
\[
v_0 = \frac{e_2 + e_3}{\sqrt{2}}.
\]
Set $f = F_p v$, so $\Pi = p + \operatorname{span}(F_p e_1, f)$, and complete $e_1, v$ to an orthonormal basis $e_1, v, v_3, \dots, v_d$ of $\C^d$. We make these choices once at every joint $p$ with $m_p > 0$, prior to forming the envelope $U$. At a point $q \in I$, we need only that two columns of $F_q$ span the direction space of $\Pi$, a property unaffected by permuting or rescaling the columns of $F_q$.

\subsection{Anisotropic harmonic tube and the phase-dependent cut}\label{subsec:anisotropic}
Put $\varepsilon = 1/4$. We first widen the local upper bound inside $\Pi$ at every $q \in I$: any displacement of norm $O(\delta e^{\varepsilon T})$ within $\Pi$ plus any displacement of norm $O(\delta)$ in arbitrary directions satisfies
\begin{equation}\label{eq:plane-widen}
U(Z) \le -T + \frac{2\varepsilon T}{k + 1} + O(1).
\end{equation}
To verify~\eqref{eq:plane-widen}, apply~\eqref{eq:Mp-line} to each of the two selected lines at $q$ spanning $\Pi$, using all $k$ selected points of each line (so $\beta_q = \gamma_q = 1/k$ in both applications), with
\[
u = \frac{2k}{k + 1}(\varepsilon T + C).
\]
Since $k \ge 3$, $u/T = \frac{k}{2(k+1)} + O(T^{-1})$ stays in a compact subinterval of $(0,1)$ for large $T$. Averaging the two vectors of logarithmic radii and using convexity of $M_q$ yields the logarithmic radius $\varepsilon T + C$ in the two coordinates spanning $\Pi$ and $\frac{2}{k+1}(\varepsilon T + C) > 0$ in the remaining $d - 2$ coordinates, at logarithmic height $u/k + O(1) = \frac{2\varepsilon T}{k+1} + O(1)$. Taking $C$ large enough to absorb the fixed change of basis inside $\Pi$ proves~\eqref{eq:plane-widen}.

Parametrize $\ell$ by $L(t) = p + t F_p e_1$, and excise boundary discs of enlarged radius $\delta e^{\varepsilon T}$ around the $m$ points $q \in I$ and radius $\delta$ around the other $k - m$ points $q \notin I$. (The enlarged longitudinal discs allow us to use the single vector $f$ uniformly across $I$ even when the selected lines in $\Pi$ at different $q \in I$ have different longitudinal components.) We construct three harmonic functions on the same punctured line: on each enlarged circle, the logarithmic radius along $f$ increases by $\varepsilon T$, the other transverse radii stay fixed, and the height increases by $2\varepsilon T/(k+1)$. For $b \in \{0, 1, 2/(k+1)\}$, put
\begin{equation}\label{eq:Hb}
A = \frac{m\varepsilon}{1-\varepsilon} = \frac{m}{3}, \qquad
\lambda_b = \frac{1 + bA}{k + A}, \qquad
H_b(t) = (\lambda_b - 1)T + \sum_{q \sim \ell} c_q(b) \log\abs{t - t_q},
\end{equation}
where $c_q(b) = \lambda_b$ for $q \notin I$ and $c_q(b) = (\lambda_b - b\varepsilon)/(1-\varepsilon)$ for $q \in I$. Direct calculation checks $\sum_{q \sim \ell} c_q(b) = 1$, and on the boundary circles $H_b$ equals $-T + b\varepsilon T + O(1)$ at $I$ and $-T + O(1)$ elsewhere.

Using $H_1$ along $f$, $H_0$ along $F_p v_3,\dots,F_p v_d$, and $H_{2/(k+1)}$ for the height gives
\begin{equation}\label{eq:anisotropic-tube}
\max_{\abs{w_2},\dots,\abs{w_d} \le 1}
U\biggl(L(t) + e^{H_1(t)} w_2 f + e^{H_0(t)} \sum_{j=3}^d w_j F_p v_j\biggr)
\le H_{2/(k+1)}(t) + O(1)
\end{equation}
outside the excised discs. Indeed, the maximum absorbs independent unit phases in $w_2$ and $(w_3,\dots,w_d)$, so as in Lemma~\ref{lem:tube} the difference is subharmonic and bounded above near infinity;~\eqref{eq:plane-widen} controls the enlarged circles at $I$, and~\eqref{eq:local-growth} controls the remaining circles.

On $\abs{t} = \delta e^{T/2}$, since $p \notin I$ we have $H_b(t) = -T + \lambda_b T/2 + O(1)$. Fixing transverse displacements in discs of radii $c\,\delta e^{\lambda_b T/2}$ (common to the whole circle) and applying the maximum principle in $t$, Lemma~\ref{lem:slopes} in the rotated orthonormal frame $e_1, v, v_3,\dots,v_d$ (divided by $T/2$, with bounded shifts absorbed into $O(T^{-1})$ via $\abs{x}_1 \le 1$) gives
\[
x_1 + \lambda_1 x_v + \lambda_0\biggl(\sum_{j=2}^d x_j - x_v\biggr) \le \lambda_{2/(k+1)} + O(T^{-1}),
\qquad
x_v = \biggl\lvert\sum_{j=2}^d \overline{\nu_j}\sqrt{x_j}\, e^{i\theta_j}\biggr\rvert^2,
\]
where $x_v$ is twice the squared modulus of the new second coordinate. Multiplying through by $k + A$ yields the phase-dependent cut
\begin{equation}\label{eq:phase-cut}
k x_1 + \sum_{j=2}^d x_j + A\biggl(x_1 + x_v - \frac{2}{k + 1}\biggr) \le 1 + O(T^{-1}).
\end{equation}

\subsection{The angular constraint and excluded measure}\label{subsec:interference}
The first two terms of~\eqref{eq:phase-cut} already define $S_k$, so the extra term helps only where $x_1 + x_v > 2/(k+1)$. Adding the first and $j$-th inequalities of $S_k$ yields $x_1 + x_j \le 2/(k+1)$ for every $j \ge 2$. Consequently, for any unit transverse vector $v$,
\[
x_1 + \int_{\T^d} x_v\,\dd\sigma(\theta) = \sum_{j=2}^d \abs{\nu_j}^2 (x_1 + x_j) \le \frac{2}{k + 1},
\]
so if $x_v$ is replaced by its average over the angles, \eqref{eq:phase-cut} follows from the inequalities defining $S_k$ and gives nothing new.

Without averaging, however, for $v = v_0$ and $\phi = \theta_2 - \theta_3$ we have $x_{v_0} = \frac{1}{2}(x_2 + x_3) + \sqrt{x_2 x_3}\cos\phi$. At the symmetric vertex $x_1 = x_2 = x_3 = 1/6$ of $S_4$ in dimension three (where all original cuts are tight), the limiting form of~\eqref{eq:phase-cut} for $A > 0$ becomes $(2 + \cos\phi)/6 \le 2/5$, which is strictly violated on the phase cap $\cos\phi > 2/5$ even though the average is $1/3 < 2/5$ (Figure~\ref{fig:phase}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, scale=1.0, every node/.style={font=\small}]
  \begin{scope}[shift={(0,0)}]
    \fill[figBlush]
      (-1.2172, 2.1) --
      plot[domain=-1.1593:1.1593, samples=60] ({\x*1.05}, {1.5 + 1.5*cos(\x r)})
      -- (1.2172, 2.1) -- cycle;

    \draw[->, figGray, line width=0.7pt] (-3.55, 0) -- (3.70, 0) node[right, font=\footnotesize] {$\phi = \theta_2 - \theta_3$};
    \draw[->, figGray, line width=0.7pt] (-3.45, -0.15) -- (-3.45, 3.45) node[above, font=\footnotesize] {$x_1 + x_{v_0}$};

    \draw[figGray, dashed, line width=0.75pt] (-3.45, 1.5) -- (3.45, 1.5) node[right, font=\scriptsize, figGray] {phase average $\frac{1}{3}$};
    \draw[figWarm, line width=0.85pt] (-3.45, 2.1) -- (3.45, 2.1) node[right, font=\scriptsize, figWarm] {cut threshold $\frac{2}{5}$};

    \draw[figWarm, densely dotted, line width=0.75pt] (-1.2172, 0) -- (-1.2172, 2.1);
    \draw[figWarm, densely dotted, line width=0.75pt] (1.2172, 0) -- (1.2172, 2.1);

    \draw[figNavy, line width=1.35pt, domain=-3.1416:3.1416, samples=120]
      plot ({\x*1.05}, {1.5 + 1.5*cos(\x r)});

    \foreach \y/\lbl in {0/$\frac{1}{6}$, 1.5/$\frac{1}{3}$, 2.1/$\frac{2}{5}$, 3.0/$\frac{1}{2}$} {
      \draw[figGray] (-3.52, \y) -- (-3.38, \y);
      \node[left, font=\scriptsize, figNavy] at (-3.52, \y) {\lbl};
    }

    \foreach \x/\lbl in {-3.2987/$-\pi$, 0/$0$, 3.2987/$\pi$} {
      \draw[figGray] (\x, -0.07) -- (\x, 0.07);
      \node[below, font=\scriptsize, figNavy] at (\x, -0.09) {\lbl};
    }

    \node[font=\scriptsize\bfseries, figWarm] at (0, 2.45) {excluded};
    \node[font=\scriptsize, figWarm] at (0, 3.30) {$\cos\phi > \frac{2}{5}$};
    \draw[->, figWarm, line width=0.55pt] (0, 3.12) -- (0, 2.75);
  \end{scope}
\end{tikzpicture}
\caption{The value of $x_1 + x_{v_0} = (2 + \cos\phi)/6$ at the symmetric vertex $x_1 = x_2 = x_3 = 1/6$ for $d = 3$, $k = 4$. The phase mean $1/3$ lies below the cut threshold $2/5$, but constructive interference near $\phi = 0$ excludes the shaded cap $\cos\phi > 2/5$.}
\label{fig:phase}
\end{figure}

We now measure a positive-volume layer just inside the face $k x_1 + \sum_{j=2}^d x_j = 1$ where the gain from the angular term overcomes the slack in the first cut.

\begin{proof}[Proof of Theorem~\ref{thm:loss}]
At each joint $p$ with $m = m_p > 0$, put $a = 1/(k+2)$ and $u = (1 - \sum_{j=2}^d x_j)/k$. For fixed $x_2,\dots,x_d$, the first cut of $S_k$ is $x_1 \le u$ with slack $k(u - x_1)$. Consider the compact layer $\Omega_p \subset \R^d \times \T^d$ of thickness $ma/(25k)$ along this face:
\begin{equation}\label{eq:block}
\begin{gathered}
\frac{9a}{10} \le x_2, x_3 \le \frac{19a}{20}, \qquad
0 \le x_j \le \frac{1}{100 d k} \quad (4 \le j \le d), \\
u - \frac{m a}{25 k} \le x_1 \le u, \qquad
\dist(\theta_2 - \theta_3, 2\pi\Z) \le \frac{\pi}{8}.
\end{gathered}
\end{equation}
Because $k \ge 3$, we have $\sum_{j=4}^d x_j \le \frac{1}{100k} \le \frac{a}{60}$, so $u \ge a$, and $m < k$ gives $x_1 \ge 0.96 a$ as strictly the largest coordinate. Hence $x_1 \le u$ implies $\Omega_p \subset S_k \times \T^d$.

On $\Omega_p$, the phase restriction yields $x_{v_0} \ge 0.9 a(1 + \cos(\pi/8)) > 1.71 a$. Choosing $v$ sufficiently close to $v_0$ (independently of $T$) gives $x_v \ge 1.70 a$ throughout $\Omega_p$. Since $2/(k+1) \le 2.5 a$ for $k \ge 3$, the parenthetical term in~\eqref{eq:phase-cut} is at least $0.16 a$, while the first two terms sum to at least $1 - ma/25$. With $A = m/3$, the left-hand side of~\eqref{eq:phase-cut} is at least
\[
1 + m a\biggl(\frac{0.16}{3} - \frac{1}{25}\biggr) = 1 + \frac{m a}{75} > 1,
\]
so for all large $T$ the entire block $\Omega_p$ is disjoint from $\cE_{p,T}$.

The normalized angular fraction is $1/8$, so the $(\dd x\,\dd\sigma)$-measure of $\Omega_p$ is
\[
W_p = \frac{m a^3}{80\,000\, k}(100 d k)^{-(d-3)} \ge \frac{c_d m}{k} V_k,
\]
using $k(k+1)/(k+2)^2 \ge 12/25$ (for $k \ge 3$) and $k + j \ge k$ ($j \ge 3$). Set $W_p = 0$ when $m_p = 0$. By~\eqref{eq:slope-cut}, every contact at $p$ lies in an $O(T^{-1})$ enlargement of $S_k$ whose volume tends to $V_k$, while $\Omega_p \subset S_k \times \T^d$ is excluded. Subtracting $W_p$ at each joint in~\eqref{eq:mass-identity} and letting $T \to \infty$ gives
\[
\frac{1}{d!} \le J V_k - \sum_{p \in \cJ} W_p \le V_k\biggl(J - \frac{c_d}{k}\sum_{p \in \cJ} m_p\biggr).
\]
Dividing by $V_k$ yields~\eqref{eq:loss}.
\end{proof}

% ============================================================================
\section{Hyperplane recovery, stability, and equality}\label{sec:recovery}
% ============================================================================

By Theorem~\ref{thm:loss}, deleting a few points makes the transverse basis constant along every line, and this basis determines a set of hyperplanes through the line. It remains to bound the total number of distinct hyperplanes, which we do by applying the numerical joints bound in dimension $d - 1$ inside each of them. This part of the argument works over the original field $\F$.

\subsection{Consensus transverse bases and candidate hyperplanes}\label{subsec:consensus}
For each line $\ell \in \cL$, pick a most frequent set $\cB_\ell$ among $\{\cD_{p,\ell} : p \sim \ell\}$ (occurring at least $h$ times). Delete a joint $p \in \cJ$ if $\cD_{p,\ell} \ne \cB_\ell$ for some $\ell \sim p$, and call the remaining points \emph{good}. At every deleted joint $p$, some direction in $\cB_\ell \setminus \cD_{p,\ell}$ occurs at least $h$ times on $\ell$, so $m_p \ge h$. Writing $b$ for the number of deleted points, Theorem~\ref{thm:loss} gives
\begin{equation}\label{eq:deleted}
b \le \frac{1}{h} \sum_{p \in \cJ} m_p \le \frac{k s}{c_d h}.
\end{equation}

The transverse basis $\cB_\ell$ determines a set $\cH_\ell$ of $d - 1$ affine hyperplanes through $\ell$: omit one direction of $\cB_\ell$ at a time and take the inverse image of the span of the others under $Z \mapsto (Z - q) \bmod \dir(\ell)$ (equivalently, span $\ell$ with any $d - 2$ other selected lines at a joint realizing $\cB_\ell$). Their intersection is precisely $\ell$. At every good point $p$, the $d$ hyperplanes spanned by any $d - 1$ of its selected lines form a set $\cH_p$ of size $d$ intersecting at $\{p\}$, whose $(d-1)$-subsets are exactly the sets $\cH_\ell$ for $\ell \sim p$.

\subsection{Counting inside each hyperplane}\label{subsec:counting}
For each hyperplane $H$ appearing in $\bigcup_{\ell \in \cL} \cH_\ell$, define
\[
D_H = \#\{\ell \in \cL : H \in \cH_\ell\}, \qquad
t_H = \#\{p \text{ good} : H \in \cH_p\}, \qquad
E_H = k D_H - (d - 1) t_H.
\]
Each line counted by $D_H$ has $k$ selected incidences, and a good point $p$ contributes $d - 1$ to them if $H \in \cH_p$ and $0$ otherwise. Thus $E_H$ counts precisely the selected incidences $(p, \ell)$ with $p$ deleted and $H \in \cH_\ell$. Each deleted point contributes $d(d-1)$ to $\sum_H E_H$, so $E_H \ge 0$ and
\begin{equation}\label{eq:H-sums}
\sum_H D_H = (d - 1) L, \qquad
\sum_H t_H = d(J - b), \qquad
\sum_H E_H = d(d - 1) b.
\end{equation}

Write $D_H = \binom{x_H}{d-2}$ with $x_H \ge d - 2$. Applying the numerical bound of Theorem~\ref{thm:finite} in dimension $d - 1 \ge 2$ inside $H$ gives $(d - 1) t_H \le (x_H - d + 2) D_H$ (immediate if $t_H = 0$). Since $k = M - d + 1$ and $E_H \ge 0$, we obtain
\begin{equation}\label{eq:deficit}
(M - 1 - x_H)_+ D_H \le E_H.
\end{equation}
In a complete arrangement, every hyperplane contains $D_* = \binom{M-1}{d-2}$ lines; inequality~\eqref{eq:deficit} prices any shortfall below $D_*$.

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
If $s \ge \binom{M}{d}$, discarding all $J \le 2s$ points and choosing $\cJ_0 = \emptyset$ with any $M$ distinct hyperplanes suffices, since $h \le k$ and $L = dJ/k$. Assume otherwise, so $J = O_d(k^d)$.

Discard all hyperplanes with $x_H < d - 2 + k/2$, and denote the remaining family by $\cA$. Every discarded hyperplane has $E_H \ge k D_H / 2$, so by~\eqref{eq:H-sums} their total $D_H$ is at most $2d(d-1)b/k$, and since $(d-1)t_H \le k D_H$, at most $2db$ good points involve any discarded hyperplane.

For $H \in \cA$ with $x_H < M - 1$, each denominator $x_H - j$ ($0 \le j \le d-3$) exceeds $k/2$ and $0 \le 2(M - 1 - x_H)/k \le 1$, whence
\[
\frac{D_*}{D_H}
= \prod_{j=0}^{d-3} \left(1 + \frac{M - 1 - x_H}{x_H - j}\right)
\le \left(1 + \frac{2(M - 1 - x_H)}{k}\right)^{d-2}
\le 1 + C_d \frac{M - 1 - x_H}{k}.
\]
Hence $D_* \le D_H + C_d E_H / k$ for every $H \in \cA$ (trivially when $x_H \ge M - 1$). Summing over $\cA$ and using $kL = dJ$ (which implies $(d-1)L = M D_* + \frac{d(d-1)}{k} s$) gives
\[
\abs{\cA} D_* \le (d - 1) L + O_d(b/k) = M D_* + O_d\bigl((s+b)/k\bigr).
\]
Since $D_* \gg_d k^{d-2}$, the excess $(\abs{\cA} - M)_+$ is $O_d((s+b)/k^{d-1})$.

If $\abs{\cA} > M$, remove the excess hyperplanes in increasing order of $t_H$; their average $t_H$ is at most $dJ/M = O_d(k^{d-1})$, losing at most $O_d(s + b)$ further good points. If fewer than $M$ hyperplanes remain, pad with arbitrary distinct hyperplanes. Letting $\cJ_0$ be the set of remaining good points (each having all $d$ hyperplanes of $\cH_p$ in the final family),~\eqref{eq:deleted} bounds the total lost points by $O_d(s + b) = O_d(ks/h)$. Each line unused by $\cJ_0$ accounts for $k$ lost incidences, and each lost point accounts for at most $d$ of these, leaving $O_d(s/h)$ unused lines.
\end{proof}

\begin{remark}\label{rem:arbitrary-field}
The recovery argument works over any field, using only a direction estimate of the form~\eqref{eq:loss} with a positive dimensional constant and the $(d-1)$-dimensional numerical joints bound. Even padding works over a finite field $\F_q$: since $k \le q$, the $dq$ translates of the coordinate hyperplanes already number at least $k + d - 1$. Combining~\cite[Theorem~1.2]{Hu} with~\cite[Theorem~1.2]{CY} therefore yields Theorem~\ref{thm:stability} in arbitrary characteristic as well.
\end{remark}

\subsection{Equality in Theorem~\ref{thm:finite}}\label{subsec:equality}
\begin{proof}[Proof of equality in Theorem~\ref{thm:finite}]
By Section~\ref{subsec:weights}, equality in Theorem~\ref{thm:finite} forces $k_\ell = k = x - d + 1$ on every line, so $x = M$ is an integer and $s = 0$. For $d, k \ge 3$, Theorem~\ref{thm:stability} yields $M$ distinct hyperplanes accounting for all joints and lines. Different joints determine distinct $d$-subsets $\cH_p$ (as each intersects in a single point); since there are $\binom{M}{d}$ joints, all $d$-subsets occur and the hyperplanes are in general position, with $d$-fold intersections $\cJ$ and $(d-1)$-fold intersections $\cL$.

The small cases are immediate: for $d = 2$, equality means every pair of the $x$ lines meets in a distinct joint; for $k = 1$, the $(d-1)$-spans of the $d$ independent lines at the single joint give the $d$ hyperplanes; and for $k = 2$, the $d + 1$ joints have $\binom{d+1}{2}$ lines joining all pairs, so linear independence gives an affine $d$-simplex whose $d + 1$ facet hyperplanes yield the arrangement.
\end{proof}

% ============================================================================
\section{Complex algebraic curves}\label{sec:curves}
% ============================================================================

The proof of Lemma~\ref{lem:tube} used two properties of a parametrized complex line: a local parameter with nonzero derivative at every marked point, and logarithmic growth of coefficient $1$ at infinity. On an irreducible affine algebraic curve $C \subset \C^d$, the sum of pole orders at infinity replaces this growth cost by $\deg C$, while the harmonic tube radius absorbs the $O(\abs{t}^2)$ deviation of $C$ from its tangent line.

\begin{proof}[Proof of Theorem~\ref{thm:curves}]
Take the selected tangent vectors as the columns of $F_p$, and set $a_p = r_p = 1/z_p$ for arbitrary positive weights $z_p > 0$. By Proposition~\ref{prop:weights} with costs $D_C = \deg C \ge 1$, it suffices to prove~\eqref{eq:cy-vol} with coefficients~\eqref{eq:beta-cost} for any nonempty restriction of the selected points (restricting to that subset, we work on $\cJ$). If $k_C \le D_C$, then $\beta_{p,C} = 1$ and the corresponding cut follows from $\abs{x}_1 \le 1$.

Fix a curve $C \in \cC$ with $k_C > D_C$. Let $X$ be the compact Riemann surface normalizing the projective closure of $C$, and let $F : X \to \PP^d$ be the resulting morphism. A general hyperplane meets the closure transversely at $D_C$ smooth points, and its pullback differs from the pullback of the hyperplane at infinity $H_\infty$ by the divisor of a meromorphic function, which has degree zero; thus
\[
F^* H_\infty = \sum_\xi n_\xi [\xi], \qquad \sum_\xi n_\xi = D_C.
\]
(For the nonsingular model and the degree of a principal divisor, see~\cite[Section~7.5, Theorem~3 and Problem~7.17(b), and Section~8.1, Proposition~1]{Ful}.) Near each pole $\xi$ in a local parameter $t$, the affine coordinates of $F$ grow at most like $\abs{t}^{-n_\xi}$.

The selected smooth points have distinct lifts, again denoted $q$, at each of which a local holomorphic parameter $t$ satisfies $F(t) = q + t F_q e_i + O(\abs{t}^2)$, where $i$ is the index of $C$ at $q$. Set
\[
b_0 = \frac{k_C - D_C}{\sum_{q \sim C} z_q} > 0, \qquad
\beta_q = 1 - b_0 z_q, \qquad
\sum_{q \sim C} \beta_q = D_C = \sum_\xi n_\xi.
\]
Choose a real harmonic function $H_*$ on $X \setminus (\{q \sim C\} \cup \{\xi\})$ with local behavior $\beta_q \log\abs{t} + O(1)$ at each $q$ and $-n_\xi \log\abs{t} + O(1)$ at each $\xi$: cutting off each logarithm smoothly in a disjoint coordinate disc leaves a smooth Laplacian error of integral zero (as $\sum_q \beta_q - \sum_\xi n_\xi = 0$), which is canceled by solving the mean-zero Poisson equation on the compact Riemann surface $X$~\cite[Theorem~4, p.~99]{Don04}.

Put $H = H_* - b_0 T$. On each circle $\abs{t} = \delta_q$ about a marked point, $H = -r_q T + O(1)$. Outside these discs and away from the poles, the local-chart argument of Lemma~\ref{lem:tube} gives, for any fixed $C_0 > 0$,
\begin{equation}\label{eq:curve-tube}
\max_{\norm{w} \le C_0} U\bigl(F(t) + e^{H(t)} w\bigr) \le H(t) + O_{C_0}(1).
\end{equation}
Indeed, subtracting $H$ yields a subharmonic function bounded above near each pole by the growth of $F$ and $U$ (so it extends across the poles), with boundary values uniformly controlled by~\eqref{eq:local-growth}.

At a selected point $p$, take $u = \eta T$ with $0 < \eta < r_p$ small enough that $(2 - \beta_p)\eta < r_p$. On $\abs{t} = \delta_p e^u$ we have
\[
H(t) = -r_p T + \beta_p u + O(1), \qquad
(\delta_p e^u)^2 = o(\delta_p e^{\beta_p u}),
\]
since the ratio in the second estimate is $\exp(((2 - \beta_p)\eta - r_p)T) \to 0$. On this circle $e^{H(t)} \ge c_p \delta_p e^{\beta_p u}$ for some $c_p > 0$ independent of $T$, while the transverse polydisc of radius $\delta_p e^{\beta_p u}$ in the frame $F_p$ has Euclidean radius at most $C_p \delta_p e^{\beta_p u}$. Taking $C_0 > (C_p + 1)/c_p$ in~\eqref{eq:curve-tube} therefore accommodates both the polydisc and the quadratic error $O(\abs{t}^2)$, even if $\beta_p < 0$. Applying the maximum principle on the tangent disc for each fixed transverse displacement gives~\eqref{eq:Mp-line} with $\gamma_p = \beta_p$. Lemma~\ref{lem:slopes} and~\eqref{eq:mass-identity} then establish~\eqref{eq:cy-vol}, and Proposition~\ref{prop:weights} completes the proof.
\end{proof}

% ============================================================================
\section{Stability without a repeated transverse basis}\label{sec:open}
% ============================================================================

For fixed $d \ge 3$ and $k \to \infty$, Theorem~\ref{thm:stability} gives a vanishing proportion of exceptions whenever $s = o(h k^{d-1})$. When $h = 1$, some line carries $k$ distinct transverse bases. A single direction may still occur in many of them, and~\eqref{eq:loss} does use such repetitions, but at a joint with $m_p = 1$ it guarantees a contribution of only $c_d/k$. In dimension three the companion result~\cite[Theorem~1.1]{Hu} rules out positive excess below the scale $k^2$. When $h$ is small, the range $k^{d-1} \lesssim s = o(k^d)$ remains open.

\begin{question}\label{q:stability}
Suppose a sequence of $k$-regular configurations in characteristic zero satisfies $s = o(k^d)$ as $k \to \infty$ (with $d \ge 3$ fixed). Can one delete $o(J)$ joints so that on every line $\ell$, the transverse direction set $\cD_{p,\ell}$ is constant over all remaining joints selecting $\ell$?
\end{question}

A positive answer would give $k + d - 1$ hyperplanes accounting for all but $o(J)$ joints and $o(L)$ lines. Indeed, give each line that keeps a joint its common basis, and every other line any basis occurring on it; the counting argument of Section~\ref{sec:recovery} then applies with $b = o(J)$. Chao and Yu's conjecture~\cite[Conjecture~4.8]{CY} also allows the number of joints to vary from line to line.

% ============================================================================
\appendix
\section{Compatible ambient maps of real boxes}\label{app:real-boxes}
% ============================================================================

Can the volume comparison for the boxes of Section~\ref{subsec:homogeneous} be realized by real maps that agree along the selected lines? We give such maps in dimension three. The construction uses the strict inequality in Proposition~\ref{prop:box-surplus}, so it still depends on the complex argument.

\begin{proposition}\label{prop:real-boxes}
In dimension $d = 3$, let the boxes $B_p = \prod_{i=1}^3 [0, b_{p,\ell_{p,i}}]$ come from an additive nonnegative line allocation as in Proposition~\ref{prop:box-surplus} for a real configuration $(\cJ,\cL)$ in $\R^3$. Then there exist piecewise affine bi-Lipschitz embeddings $\Psi_p : B_p \to \R^3$ and a Lipschitz map $G : \R^3 \to \Delta_3$ with the following properties:
\begin{enumerate}
\item Each center goes to $p$, and each nondegenerate central axis maps affinely onto a segment of the corresponding selected line. On every selected line, these nondegenerate segments contain a common relatively open interval containing all its selected points.
\item On an open neighborhood in $\R^3$ of these common intervals, $G$ agrees with a single invertible affine map.
\item The composite maps $\Phi_p = G \circ \Psi_p$ cover $\Delta_3$ and satisfy $\abs{\det D\Phi_p} \le 1$ almost everywhere in the original box coordinates.
\end{enumerate}
For a box of zero volume, the embedding is taken in its relative dimension and the Jacobian assertion is vacuous.
\end{proposition}

\begin{proof}
We separate the two requirements spatially: a thin neighborhood of the central axes enforces compatibility between charts, while disjoint cuboids away from the axes carry enough total volume to cover $\Delta_3$.

Write $b_i = b_{p,\ell_{p,i}}$ and $x_i = b_i(1 + u_i)/2$ with $u \in [-1,1]^3$, keeping the full auxiliary cube $[-1,1]^3$ even when some $b_i = 0$ and restricting to $u_i = 0$ for vanishing indices only after constructing $G$. Put $a(u) = \min_i \abs{u_i}$. By Proposition~\ref{prop:box-surplus}, choose $0 < \eta < 1/8$ so small that
\begin{equation}\label{eq:Rstar}
R_* := (1 - 2\eta)^2 (1 - \eta) \sum_{p \in \cJ} \vol_3(B_p) > \frac{1}{6}.
\end{equation}

\emph{Physical charts.} Choose a unit vector on each line, and let $V_p$ have the three selected unit vectors at $p$ as columns with the third column multiplied by a constant large enough that every configuration line through $p$ with direction $v$ satisfies $a\bigl(V_p^{-1}v / \norm{V_p^{-1}v}_\infty\bigr) < \eta/8$. (There are finitely many directions, and scaling the third column drives the normalized third coordinate to zero unless $v$ is parallel to it, when the first two vanish.) Pick $\rho > 0$ small enough that the parallelepipeds $p + \rho V_p[-1,1]^3$ are pairwise disjoint and avoid all lines missing their centers; then the subsets $\{p + \rho V_p u : a(u) \ge \eta/4\}$ lie at uniform positive distance $\sigma > 0$ from the union of all configuration lines.

Fix $R > \max\bigl(\diam(\cJ) + 1,\, \max_{p,i} \rho\norm{V_p e_i}\bigr)$. Triangulate $\partial[-1,1]^3$ with the six axis endpoints $\pm e_i$ as vertices and cone the triangles from the origin, refining around $\pm e_i$ so that each triangle meets at most one axis endpoint, every cone over an incident triangle has $a(u) < \eta/4$, and the images under $p + \rho V_p$ of its other two vertices lie within $\sigma/2$ of the corresponding selected line. Define $B$ by moving each $\pm e_i$ to $\pm R e_i/(\rho\norm{V_p e_i})$, fixing all other vertices and $0$, and extending linearly on each cone; extending radially gives a piecewise linear bi-Lipschitz homeomorphism of $\R^3$.

Set $\psi_p(u) = p + \rho V_p B(u)$. Every changed cone maps into the $\sigma/2$-neighborhood of its selected line by convexity, whereas the unchanged subsets $\{a(u) \ge \eta/4\}$ are disjoint and stay at distance at least $\sigma$ from all lines. Hence every point common to two images $\psi_p([-1,1]^3)$ and $\psi_q([-1,1]^3)$ ($p \ne q$) satisfies $a(u) < \eta/4$ in both charts. Each axis segment has half-length $R$, and every selected line has some positive allocation, so each selected line admits an open interval containing all its selected points whose closure lies inside every auxiliary axis segment on that line.

Let $\chi$ equal $1$ on $[0,\eta/4]$, $0$ on $[\eta/2,1]$, and be linear in between. Pick an invertible affine map $H_0$ sending $\bigcup_p \psi_p([-1,1]^3)$ into the positive orthant, and set $C_p(u) = \varepsilon_0 \chi(a(u)) H_0(\psi_p(u))$. For small $\varepsilon_0 > 0$, these maps land in $\frac{1}{2}\Delta_3$, have Lipschitz constant at most $1$ in the original coordinates of every positive-volume box, and agree with $\varepsilon_0 H_0 \circ \psi_p$ on all overlaps.

\emph{Covering the simplex.} In each octant of every positive-volume box, write $t_i = \abs{u_i}$ and reserve the cuboid $\eta \le t_1, t_2 \le 1 - \eta$, $\eta \le t_3 \le 1$. Their original-box volumes $r_j$ sum to $R_*$. Dividing one edge of the face $\abs{y}_1 = 1$ of $\Delta_3$ in the ratios $r_j/R_*$, joining the division points to the opposite vertex, and coning from $0$ partitions $\Delta_3$ into tetrahedra $W_j$ of volumes $r_j/(6R_*)$. Normalize each cuboid affinely to $[0,1]^3$ with coordinates $(a,b,s)$ increasing in $(t_1,t_2,t_3)$. If $A, B, C$ are the base vertices of $W_j$, the map
\[
P_j(a,b,s) = R_3(s)\Bigl[A + R_2(a)\bigl((1-b)(B-A) + b(C-A)\bigr)\Bigr],
\qquad
R_m(t) = \frac{(t+\xi)^{1/m} - \xi^{1/m}}{(1+\xi)^{1/m} - \xi^{1/m}},
\]
maps onto $W_j$ with absolute Jacobian $\frac{\vol_3(W_j)}{r_j}(3R_3^2 R_3')(s)(2R_2 R_2')(a)$ in box coordinates. Because $\vol_3(W_j)/r_j = 1/(6R_*) < 1$ by~\eqref{eq:Rstar} and $m R_m^{m-1} R_m' \le ((1+\xi)^{1/m} - \xi^{1/m})^{-m} \to 1$ as $\xi \downarrow 0$, choosing a small common $\xi > 0$ makes this Jacobian less than $1$.

Extend $P_j$ to the octant by clipping $a, b, s$ to $[0,1]$ and multiplying by $\zeta(t_1)\zeta(t_2)$, where $\zeta$ equals $1$ on $[\eta, 1-\eta]$, vanishes on $[0,\eta/2] \cup [1-\eta/2, 1]$, and is linear in the gaps. Below the cuboid $R_3(0) = 0$; on either lateral gap, the bracketed vector lies on a fixed edge or vertex of $\triangle ABC$, confining the image to a plane through $0$ so the Jacobian vanishes almost everywhere outside the cuboid. Gluing across octants yields a Lipschitz map $P_p$ supported in $\{a(u) > \eta/2\}$ (take $P_p \equiv 0$ on degenerate boxes).

\emph{Gluing.} Since $\{C_p \ne 0\}$ and $\{P_p \ne 0\}$ are disjoint, define $G = (C_p + P_p) \circ \psi_p^{-1}$ on each auxiliary image. Near every overlap both formulas agree with $\varepsilon_0 H_0$, so $G$ is Lipschitz on the compact union $\bigcup_p \psi_p([-1,1]^3)$ with values in $\Delta_3$. Extending each component via $\inf_z(g(z) + \Lip(g)\norm{y - z})$ and projecting to the closed convex simplex $\Delta_3$ preserves $G$ on the union, hence agrees with $\varepsilon_0 H_0$ on an open neighborhood of the common line intervals. Restricting $\psi_p$ to the original box coordinates yields $\Psi_p$.
\end{proof}

\begin{remark}\label{rem:open-simplex}
The Jacobian bound in Proposition~\ref{prop:real-boxes} applies to $G \circ \Psi_p$ in the original box coordinates; the charts $\Psi_p$ may stretch differently along different axes. If one replaces $\Delta_3$ by the half-open simplex $\{y \in \R_{\ge 0}^3 : \abs{y}_1 < 1\}$, continuous maps on finitely many closed boxes cannot remain inside that range while covering it almost everywhere. In each positive-volume box, $\abs{\Phi_p(x)}_1 = 1$ requires $t_3 = 1$ and $\zeta(t_1) = \zeta(t_2) = 1$, which lies away from all overlaps; redefining $\Phi_p$ to be zero on that set leaves the half-open simplex covered and yields the measurable version.
\end{remark}

% ============================================================================
\section{Direct simplex dissection for hyperplane arrangements}\label{app:dissection}
% ============================================================================

For the complete arrangement of $M$ hyperplanes in general position in $\R^d$, a short piecewise-linear dissection carries the joint boxes directly onto $\Delta_d$.

Order the $M$ hyperplanes as $1,\dots,M$ and put $b = 1/(M - d + 1)$. At the joint $S = \{i_1 < \dots < i_d\}$, give the line obtained by omitting $i_j$ the coordinate $t_j \in [0,b]$, and set
\[
r_j = i_j - j = \#\{h < i_j : h \notin S\}, \qquad X_j = b r_j + t_j.
\]
Retain the part of the box $[0,b]^d$ where $t_j \le t_{j+1}$ whenever $r_j = r_{j+1}$, and apply the Jacobian-$1$ map
\[
(t_1,\dots,t_d) \longmapsto (X_1,\, X_2 - X_1,\, \dots,\, X_d - X_{d-1}).
\]
The $d$-subsets $S$ correspond bijectively to the weakly increasing sequences $0 \le r_1 \le \dots \le r_d \le M - d$, so the translated pieces tile the ordered cube $0 \le X_1 \le \dots \le X_d \le 1$ up to boundaries, and taking successive differences tiles $\Delta_d$ (Figure~\ref{fig:dissection}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex, scale=0.90, every node/.style={font=\small}]
  \begin{scope}[shift={(0,0)}, scale=3.6]
    \node[font=\footnotesize\bfseries, figNavy] at (0.55, 1.24) {(a) Ordered square $0 \le X_1 \le X_2 \le 1$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (1.13,0) node[right, font=\scriptsize] {$X_1$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0,1.12) node[left, font=\scriptsize] {$X_2$};

    \fill[figBlush] (0,0) -- (0,0.3333) -- (0.3333,0.3333) -- cycle;
    \fill[figSky]   (0,0.3333) -- (0,0.6667) -- (0.3333,0.6667) -- (0.3333,0.3333) -- cycle;
    \fill[figSky]   (0,0.6667) -- (0,1) -- (0.3333,1) -- (0.3333,0.6667) -- cycle;
    \fill[figBlush] (0.3333,0.3333) -- (0.3333,0.6667) -- (0.6667,0.6667) -- cycle;
    \fill[figBlush] (0.3333,0.6667) -- (0.3333,1) -- (0.6667,1) -- (0.6667,0.6667) -- cycle;
    \fill[figSky]   (0.6667,0.6667) -- (0.6667,1) -- (1,1) -- cycle;

    \draw[figNavy, line width=0.8pt] (0,0) -- (0,1) -- (1,1) -- cycle;
    \draw[figNavy, line width=0.65pt] (0,0.3333) -- (0.3333,0.3333) -- (0.3333,1);
    \draw[figNavy, line width=0.65pt] (0,0.6667) -- (0.6667,0.6667) -- (0.6667,1);

    \draw[figWarm, line width=1.4pt] (0.3333, 0.6667) -- (0.6667, 0.6667);
    \fill[figWarm] (0.3333, 0.3333) circle (0.015);

    \node[font=\scriptsize, figWarm] at (0.11, 0.23) {$\{1,2\}$};
    \node[font=\scriptsize, figNavy] at (0.1667, 0.50) {$\{1,3\}$};
    \node[font=\scriptsize, figNavy] at (0.1667, 0.8333) {$\{1,4\}$};
    \node[font=\scriptsize, figWarm] at (0.44, 0.56) {$\{2,3\}$};
    \node[font=\scriptsize, figWarm] at (0.50, 0.8333) {$\{2,4\}$};
    \node[font=\scriptsize, figNavy] at (0.78, 0.90) {$\{3,4\}$};

    \foreach \v/\lbl in {0.3333/{$\frac{1}{3}$}, 0.6667/{$\frac{2}{3}$}, 1/{$1$}} {
      \draw[figGray] (\v, -0.02) -- (\v, 0.02);
      \node[below, font=\scriptsize, figGray] at (\v, -0.02) {\lbl};
      \draw[figGray] (-0.02, \v) -- (0.02, \v);
      \node[left, font=\scriptsize, figGray] at (-0.02, \v) {\lbl};
    }
    \node[below left, font=\scriptsize, figGray] at (0,0) {$0$};
  \end{scope}

  \draw[->, figNavy, line width=0.9pt] (4.45, 1.85) -- (6.15, 1.85)
    node[midway, above, font=\scriptsize, figNavy] {$(X_1,\, X_2 - X_1)$};

  \begin{scope}[shift={(7.10,0)}, scale=3.6]
    \node[font=\footnotesize\bfseries, figNavy] at (0.55, 1.24) {(b) Induced tiling of $\Delta_2$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (1.13,0) node[right, font=\scriptsize] {$y_1$};
    \draw[->, figGray, line width=0.6pt] (0,0) -- (0,1.12) node[left, font=\scriptsize] {$y_2$};

    \fill[figBlush] (0,0) -- (0,0.3333) -- (0.3333,0) -- cycle;
    \fill[figSky]   (0,0.3333) -- (0,0.6667) -- (0.3333,0.3333) -- (0.3333,0) -- cycle;
    \fill[figSky]   (0,0.6667) -- (0,1) -- (0.3333,0.6667) -- (0.3333,0.3333) -- cycle;
    \fill[figBlush] (0.3333,0) -- (0.3333,0.3333) -- (0.6667,0) -- cycle;
    \fill[figBlush] (0.3333,0.3333) -- (0.3333,0.6667) -- (0.6667,0.3333) -- (0.6667,0) -- cycle;
    \fill[figSky]   (0.6667,0) -- (0.6667,0.3333) -- (1,0) -- cycle;

    \draw[figNavy, line width=0.8pt] (0,0) -- (1,0) -- (0,1) -- cycle;
    \draw[figNavy, line width=0.65pt] (0.3333,0) -- (0.3333,0.6667);
    \draw[figNavy, line width=0.65pt] (0.6667,0) -- (0.6667,0.3333);
    \draw[figNavy, line width=0.65pt] (0,0.3333) -- (0.3333,0);
    \draw[figNavy, line width=0.65pt] (0,0.6667) -- (0.6667,0);
    \draw[figNavy, line width=0.65pt] (0.3333,0.3333) -- (0.6667,0);

    \draw[figWarm, line width=1.4pt] (0.3333, 0.3333) -- (0.6667, 0);
    \fill[figWarm] (0.3333, 0) circle (0.015);

    \node[font=\scriptsize, figWarm] at (0.11, 0.11) {$\{1,2\}$};
    \node[font=\scriptsize, figNavy] at (0.16, 0.34) {$\{1,3\}$};
    \node[font=\scriptsize, figNavy] at (0.16, 0.67) {$\{1,4\}$};
    \node[font=\scriptsize, figWarm] at (0.44, 0.11) {$\{2,3\}$};
    \node[font=\scriptsize, figWarm] at (0.50, 0.34) {$\{2,4\}$};
    \node[font=\scriptsize, figNavy] at (0.78, 0.11) {$\{3,4\}$};

    \foreach \v/\lbl in {0.3333/{$\frac{1}{3}$}, 0.6667/{$\frac{2}{3}$}, 1/{$1$}} {
      \draw[figGray] (\v, -0.02) -- (\v, 0.02);
      \node[below, font=\scriptsize, figGray] at (\v, -0.02) {\lbl};
      \draw[figGray] (-0.02, \v) -- (0.02, \v);
      \node[left, font=\scriptsize, figGray] at (-0.02, \v) {\lbl};
    }
    \node[below left, font=\scriptsize, figGray] at (0,0) {$0$};
  \end{scope}
\end{tikzpicture}
\caption{Direct simplex dissection for $M = 4$ lines in $\R^2$ ($d = 2$, $b = 1/3$). The six retained pieces of $[0,1/3]^2$ tile (a) the ordered square $0 \le X_1 \le X_2 \le 1$ and (b) the simplex $\Delta_2$. The highlighted pieces $\{1,2\}$, $\{2,3\}$, $\{2,4\}$ belong to line $h = 2$ and fit together along the marked transition boundaries.}
\label{fig:dissection}
\end{figure}

Fix the $d - 1$ labels of a line. As the remaining label traverses the complementary list, its $X$-coordinate visits successive intervals of length $b$. At each transition, its old $t$-coordinate ends at $b$ and its new one begins at $0$. The order constraints force the same change on every fixed label it crosses: each such label moves from position $j$ to $j - 1$, so its rank increases by $1$ and its $X$-coordinate remains $br + b = b(r+1)$, while all other fixed coordinates stay unchanged. Thus the ordered $X$-tuples agree on the two retained faces. (Appendix~\ref{app:real-boxes} gives a different kind of agreement, on open neighborhoods of line segments in space.)

For the six planes of Example~\ref{ex:six-planes} ($M = 6$, $d = 3$, $b = 1/4$), the twenty triples yield $4$, $12$, and $4$ sequences with three, two, and one distinct ranks, respectively, giving total volume
\[
\frac{1}{4^3}\left(4 + \frac{12}{2} + \frac{4}{6}\right) = \frac{1}{6}.
\]

% ============================================================================


\begin{thebibliography}{CEG+92}

\bibitem[BT76]{BT76}
E.~Bedford and B.~A.~Taylor,
\emph{The Dirichlet problem for a complex Monge--Amp\`ere equation},
Invent. Math. \textbf{37} (1976), no.~1, 1--44.

\bibitem[BCT06]{BCT06}
J.~Bennett, A.~Carbery, and T.~Tao,
\emph{On the multilinear restriction and Kakeya conjectures},
Acta Math. \textbf{196} (2006), no.~2, 261--302.

\bibitem[Ber09]{Ber09}
R.~J.~Berman,
\emph{Bergman kernels for weighted polynomials and weighted equilibrium measures of $\C^n$},
Indiana Univ. Math. J. \textbf{58} (2009), no.~4, 1921--1946.
Numbering as in \texttt{arXiv:math/0702357v2}.

\bibitem[CI14]{CI14}
A.~Carbery and M.~Iliopoulou,
\emph{Counting joints in vector spaces over arbitrary fields},
preprint (2014), \texttt{arXiv:1403.6438}.

\bibitem[CY]{CY}
T.-W.~Chao and H.-H.~H.~Yu,
\emph{Tight bound and structural theorem for joints},
preprint (2023), \texttt{arXiv:2307.15380v3}; all locators refer to this version.

\bibitem[CEG+92]{CEG92}
B.~Chazelle, H.~Edelsbrunner, L.~J.~Guibas, R.~Pollack, R.~Seidel, M.~Sharir, and J.~Snoeyink,
\emph{Counting and cutting cycles of lines and rods in space},
Comput. Geom. \textbf{1} (1992), no.~6, 305--323.

\bibitem[Don04]{Don04}
S.~K.~Donaldson,
\emph{Riemann Surfaces},
lecture notes, Imperial College London, December 2004.

\bibitem[Dvi09]{Dvi09}
Z.~Dvir,
\emph{On the size of Kakeya sets in finite fields},
J. Amer. Math. Soc. \textbf{22} (2009), no.~4, 1093--1097.

\bibitem[FS05]{FS05}
S.~Feldman and M.~Sharir,
\emph{An improved bound for joints in arrangements of lines in space},
Discrete Comput. Geom. \textbf{33} (2005), no.~2, 307--320.

\bibitem[Ful08]{Ful}
W.~Fulton,
\emph{Algebraic Curves: An Introduction to Algebraic Geometry},
electronic edition, 2008.

\bibitem[G10]{G10}
L.~Guth,
\emph{The endpoint case of the Bennett--Carbery--Tao multilinear Kakeya conjecture},
Acta Math. \textbf{205} (2010), no.~2, 263--286.

\bibitem[G12]{G12}
L.~Guth,
\emph{Why polynomials? Part~1},
MIT 18.S997, Lecture~5, Fall 2012.

\bibitem[G15]{G15}
L.~Guth,
\emph{Introduction to the polynomial method and incidence geometry},
Namboodiri Lecture~1, University of Chicago, 2015.

\bibitem[G16]{G16}
L.~Guth,
\emph{Polynomial Methods in Combinatorics},
University Lecture Series, vol.~64, American Mathematical Society, Providence, RI, 2016.

\bibitem[GK10]{GK10}
L.~Guth and N.~H.~Katz,
\emph{Algebraic methods in discrete analogs of the Kakeya problem},
Adv. Math. \textbf{225} (2010), no.~5, 2828--2839.

\bibitem[GS15]{GS15}
L.~Guth and A.~Suk,
\emph{The joints problem for matroids},
J. Combin. Theory Ser. A \textbf{131} (2015), 71--87.

\bibitem[Hu]{Hu}
X.~Hu,
\emph{A quadratic gap for regular joints over arbitrary fields},
companion manuscript, 2026.

\bibitem[KSS10]{KSS10}
H.~Kaplan, M.~Sharir, and E.~Shustin,
\emph{On lines and joints},
Discrete Comput. Geom. \textbf{44} (2010), no.~4, 838--843.

\bibitem[Qui10]{Qui10}
R.~Quilodr\'an,
\emph{The joints problem in $\R^n$},
SIAM J. Discrete Math. \textbf{23} (2009/10), no.~4, 2211--2213.

\bibitem[YZ23]{YZ23}
H.-H.~H.~Yu and Y.~Zhao,
\emph{Joints tightened},
Amer. J. Math. \textbf{145} (2023), no.~2, 569--583.

\bibitem[Zha20]{Zha20}
R.~Zhang,
\emph{A proof of the Multijoints Conjecture and Carbery's generalization},
J. Eur. Math. Soc. (JEMS) \textbf{22} (2020), no.~8, 2405--2417.

\end{thebibliography}
\end{document}